%% file: rectangle.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={An inverse theorem for local affine correlations at arbitrary prime thresholds},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\bZ}{\widehat{\Z}}

\newcommand{\cD}{\mathcal D}
\newcommand{\conj}{\mathcal C}
\newcommand{\cond}{\operatorname{cond}}

\newcommand{\cA}{\mathcal A}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ov}[1]{\overline{#1}}

\newcommand{\cJ}{\mathcal J}
\newcommand{\cN}{\mathcal N}
\newcommand{\bft}{\mathbf t}

\newcommand{\Gram}{\mathcal G}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cR}{\mathcal R}

\newcommand{\mH}{\mathfrak H}

\newcommand{\har}{\mathrm{har}}

\begin{document}
\begin{center}
{\LARGE\bfseries An inverse theorem for local affine correlations\\[3pt] at arbitrary prime thresholds\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Fix integral affine forms $a_jn+b_j$ with positive slopes and
distinct roots. Split each value into its part supported
on primes up to $y_j$ and the remaining cofactor. Apply a
multiplicative function to the first part and an arbitrary
weight to the second. All these functions are bounded by one
and may vary with $X$. Suppose the product has a large average
local Gowers norm of order $s$ on $[X,2X]$, taking at each
point the supremum over nearby intervals of length at least $H$.

Assuming GRH for Dirichlet $L$-functions, we propose a proof
that as $H$ and $\min_j y_j$ tend to infinity at any rates,
each multiplicative function is at bounded pretentious distance
up to its own threshold from a twist $\chi_j(n)n^{\mathrm{i}t_j}$ of
bounded conductor. For $k$ forms we obtain
\[
           \left|\sum_j (b_j/a_j)^l t_j\right|
                  \ll X^l (X/H)^s\qquad(0\le l<k).
\]
We characterize when some choice of weights gives a large
local norm, allowing an imposed periodic factor. Character
twists then suffice as weights. For $s\ge2$, on a subsequence
they give large correlations with polynomial phases of degree
$<s$ on every length $H$ window through all but $o(X)$ points. We give sharp conditions for this
conclusion with the original weights. With two thresholds
bounded by a power of $\log X$, two cofactor weights can
reproduce any fixed smooth profile of $n/X$ up to a constant
factor in the local norms at $H=X^{1-o(1)}$.

The main difficulty is to constrain the product at the same
primes when $X/H$ grows slowly. We make the spacing of the
forms a second variable and keep nilsequences of a ratio
preserved by dilations. The Mellin transforms using
these tests concentrate at a common height.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.025em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
{\footnotesize\tableofcontents}
\clearpage
\input{question}
\input{choice}

\input{strategy}

\input{reduction}

\input{arithmetic}

\input{grids}

\input{transfer}

\input{observations}

\input{lifting}

\input{comparison}

\input{models}

\input{pairs}

\input{horizontal}

\input{descent}

\input{frequencies}

\input{concentrated}

\input{high}

\input{closing}

\input{realization}

\input{witness}

\input{necessity}
\input{given}
\input{synthesis}
\input{references}

\end{document}

%% file: question.tex
\section{Two frequencies in a short interval}\label{sec:question}

Consider a product at $n$ and $n+1$. Even for pure powers
there are two frequencies to track. Indeed
\begin{equation}\label{eq:two}
          n^{\mathrm{i}(t-u)}(n+1)^{\mathrm{i}u}
                       = n^{\mathrm{i}t}\exp(\mathrm{i}u\log(1+1/n)).
\end{equation}
On $[X,2X]$ the phase on the right has derivative
$t/n-u/(n(n+1))$. If $Q=X/H\ge1$, the choices $t=cQ$
and $u=cXQ$ with $c$ small give large means on
\emph{every} interval of length $H$. The two input powers
can have nearly opposite heights of order $XQ$, whereas
their product at a common prime $p$ is just $p^{\mathrm{i}t}$.

Suppose next that only the behavior under multiplication by
primes up to $y$ is prescribed. We will ask what a large
local mean forces on the product at the common primes.
The case $H\asymp X$ belongs to the theory of ordinary
affine correlations. The difficulty here is already present
at lengths such as
\begin{equation}\label{eq:example}
       H=\lfloor X/\log X\rfloor,\qquad
       y=\exp\big((\log\log\log X)^2\big).
\end{equation}
A different constant phase can occur on each short interval.
A global sum may lose all of them by cancellation. At the
same time, the primes up to $y$ are too few for arguments
that use multiplicativity beyond powers of $\log X$.
The height we need in the product is only of order
$\log X$ in this example.

Here is a reason for keeping track of the spacing as we
change scales. On dilating both arguments by $a$, write
$m=an$. They become $m$ and $m+a$. The ratio
\[
                   v=\frac{Xa}{m}
\]
is fixed by the simultaneous dilation of $m$ and $a$.
In these variables the second factor on the right of
\eqref{eq:two} is $\exp(\mathrm{i}u\log(1+v/X))$. It survives
every comparison by dilations. More generally our argument
leaves room for a polynomial orbit on a nilmanifold
evaluated at $v$. To bound $t$ we must separate this
entire class of functions of $v$ from the logarithm of $m$.

\subsection{Observations at the forms}

Let $\N$ be the positive integers, $\D=\{z\in\C:|z|\le1\}$
and $\T=\{z\in\C:|z|=1\}$. Write $e(t)=\exp(2\pi\mathrm{i}t)$.
All logarithms without a subscript are natural. A
multiplicative function takes the value one at one and
respects products of coprime integers. For $y\ge2$ set
\[
 S_y(n)=\prod_{p\le y}p^{v_p(n)},\qquad R_y(n)=n/S_y(n)
\]
with $p$ prime. At one site consider
\begin{equation}\label{eq:reading}
       F(n)=f(S_y(n))\,h(R_y(n))\,B(R_y(n)).
\end{equation}
Here $f:\N\to\D$ and $h:\N\to[0,1]$ are multiplicative,
and $B:\N\to\D$ is arbitrary. For $h=1$ the weight on the
cofactor is completely free. For $h=|f|$ this is the
family $f(n)B'(R_y(n))$ for arbitrary disk-valued $B'$,
since a phase of $f$ on the cofactor can be absorbed in
the weight. We need no rule relating values on prime
powers to values on primes.

Fix $k\ge1$, $M\ge1$ and integral forms
\[
       L_j(n)=a_j n+b_j,\qquad a_j>0,\qquad
       \beta_j=b_j/a_j\quad\text{pairwise distinct}
                    \quad(1\le j\le k).
\]
As $X\to\infty$ write
\begin{equation}\label{eq:parameters}
 \begin{gathered}
 J_X=[X,2X]\cap\Z,\qquad
     2\le y_j\le X,\qquad y_*=\min_j y_j\longrightarrow\infty,\\
 H\in\N,\qquad H\le|J_X|,\quad H\to\infty,\qquad
                                  Q=\max(1,X/H).
 \end{gathered}
\end{equation}
Use an observation \eqref{eq:reading} at each site with its
own $y_j$. Let $\psi:\Z\to\D$ be $M$-periodic and put
\begin{equation}\label{eq:array}
                    A(n)=\psi(n)\prod_j F_j(L_j(n))
                        \qquad(n\in J_X).
\end{equation}
The arguments are positive for large $X$. All functions,
including $\psi$, may depend on $X$. The weights can be
chosen together. Each is evaluated only on its own cofactor.

For a finite integer interval $I$ and a fixed integer $s\ge1$
write $d_s=2^s$ and
\begin{equation}\label{eq:cube}
           \|A\|_{U^s(I)}^{d_s}
      =\E_{n,\mathbf d}\prod_{\nu\in\{0,1\}^s}
                           \conj^{|\nu|} A(n+\nu\cdot\mathbf d),
\end{equation}
with $\conj$ complex conjugation. The probability is uniform
on the integer tuples with all vertices in $I$. We allow
zero and negative steps. We say norm also for the seminorm
$U^1$, the modulus of the mean. Fix $C_0>0$ and write
\begin{align}
 \cJ_H(x)&=\{I\subset J_X:\ I\text{ an interval},\quad
         |I|\ge H,\quad \operatorname{dist}(x,I)\le C_0 |I|\},\notag\\
 \cN_{s,H}(A)&=\frac1X\sum_{x\in J_X}
                    \sup_{I\in\cJ_H(x)}\|A\|_{U^s(I)} .        \label{eq:norm}
\end{align}
The interval may be chosen after observing the values.
The denominator $X$ instead of $|J_X|$ changes bounded
averages by $o(1)$.

\subsection{The inverse theorem}

For multiplicative functions with values in the disk set
\[
   \cD(f,g;y)^2=\sum_{p\le y}
                          \frac{1-\Re(f(p)\ov{g(p)})}{p}.
\]
The expression $\chi n^{\mathrm{i}t}$ denotes $n\mapsto \chi(n)n^{\mathrm{i}t}$.
Use the height of a vector of frequencies
\begin{equation}\label{eq:height}
           \mH_X(\bft)=
         \max_{0\le l<k}X^{-l}\left|\sum_j\beta_j^l t_j\right|,
                               \qquad 0^0=1 .
\end{equation}
For \eqref{eq:two} this is $\max(|t|,|u|/X)$.

Throughout, GRH means the generalized Riemann hypothesis
for Dirichlet $L$-functions. For this input see Alp\"oge's
announcement with Claude and the compact Lean development
in \cite{Alpoge}, or \cite[Corollary 1.2]{OAI} over the
rationals. We state the dependence on GRH explicitly.

\begin{thm}[Local inverse theorem]\label{thm:inverse}
Assume GRH. If $\cN_{s,H}(A)\ge\delta$ for fixed
$\delta>0$, there are primitive characters $\chi_j$ of
bounded conductors and real $t_j$ with
\begin{equation}\label{eq:conclusion}
      \max_j\cD(f_j,\chi_j n^{\mathrm{i}t_j};y_j)\ll1,\qquad
                                \mH_X(\bft)\ll Q^s .
\end{equation}
In particular there is a primitive character $\chi$ of
bounded conductor and a real $\tau$ such that
\begin{equation}\label{eq:common}
           |\tau|\ll Q^s,\qquad
           \cD\left(\prod_j f_j,\chi n^{\mathrm{i}\tau};y_*\right)\ll1 .
\end{equation}
The bounds hold for all sufficiently large $X,H,y_*$,
depending only on $\delta,s,C_0,M$ and the forms.
\end{thm}

The last assertion follows from the first by multiplying
the twists and taking the inducing primitive character,
at bounded cost at the primes of the conductors. One can
use the product triangle inequality for $\cD$, obtained at
each prime by representing disk values as expectations of
independent unit phases and taking the $L^2$ norm of the
difference. Our proof goes in the other direction.
We prove \eqref{eq:common} in the missing range of
\cite[Theorem 2.2 and (2.10)]{R}. The same theorem then
gives \eqref{eq:conclusion} and the one-variable bounds
used below.

Inverting the fixed Vandermonde matrix gives
$|t_j|\ll X^{k-1}Q^s$. The moment bound is more informative.
On a length $H$ interval the $s$-th derivative of
$\sum_j t_j\log L_j$ in the coordinate scaled to that
interval is $O(1)$ by \eqref{eq:conclusion}. Lower degrees
can be removed exactly in \eqref{eq:cube}. In particular
a large average of the maximal absolute correlations against
polynomial phases of degree less than $s$, normalized by
interval length, implies the same conclusion. Indeed the
norm dominates each such correlation up to a fixed factor
by zero extension and differencing.

The power of $Q$ is already needed at $y_j=X$
\cite[Theorem 7.2]{E}. To see the roles of the moments
one at a time, choose any $0\le b<k$ and prescribe
\[
       \sum_j\beta_j^l t_j=
                 \ind_{l=b}\epsilon X^b Q^s\quad(0\le l<k)
\]
by Vandermonde inversion, with $\epsilon>0$ small and fixed.
Use $F_j(n)=n^{\mathrm{i}t_j}$ and $\psi=1$. The derivative estimate
just mentioned, proved in Section~\ref{sec:realization},
bounds the cube phase by $O(\epsilon)$ on all length $H$
intervals. But any other choice in \eqref{eq:conclusion}
has polynomial heights, hence differs at each site by
$O(1/\log X)$ in height by the separation argument of
\cite[Section 16]{T} under GRH. Thus even this particular
moment cannot be reduced to $o(X^bQ^s)$ in general.

%% file: choice.tex
\section{Which weights can give a large norm?}\label{sec:choice}

Keep $f_j,h_j,\psi$ and the thresholds given, and allow
a choice of $B_j$. In this section we give a criterion
that uses only one-variable sums and two factors of a
prescribed model. One consequence has a particularly
simple formulation.

\begin{cor}[Choice by character twists]\label{cor:choice}
Assume GRH. If, for one choice of the weights, we have
$\limsup\cN_{s,H}(A)>0$, this also holds for weights
of the form
\begin{equation}\label{eq:weights}
                   B_j(d)=\chi_j(d)d^{\mathrm{i}T_j}
\end{equation}
with primitive characters of bounded conductor and
$\mH_X(\mathbf T)\ll Q^s$. This holds also for $s=1$
with the original $\psi$.
\end{cor}

We make no assertion that these weights attain the same
value. In particular the heights in \eqref{eq:weights}
are selected in response to the data. There is a different
threshold for the validity of an asymptotic formula using
arbitrary given weights with twists specified in advance
\cite[Theorem 2.1]{T}.

\subsection{The factors in the criterion}

The following one-variable test is \cite[(1.8)]{R}.
At a single site with a candidate pair $(\chi,t)$ put
$z^\circ=\min(y,(\log X)^{1/4})$ and define
\begin{align}
   g(b)&= f(R_{z^\circ}(b))
          \ov{\chi(R_{z^\circ}(b))}R_{z^\circ}(b)^{-\mathrm{i}t},
                    \qquad S_y(b)=b,\notag\\
   \cA(f,h;\chi,t,y)&=\frac1X
          \sum_{\substack{d\le X\\R_y(d)=d}}h(d)
                 \left|\sum_{\substack{b\le X/d\\S_y(b)=b}} g(b)\right|.
                                                        \label{eq:maximum}
\end{align}
Write $\cA_j$ for its value at site $j$. This is the
maximum modulus of the sum obtained by putting a weight
of modulus at most one on each inner sum. It tests whether
one can avoid cancellation at a single site. If
$\log y=o(\log X)$ and the distance in \eqref{eq:conclusion}
is bounded, $\cA\gg1$ is equivalent to
$\sum_{y<p\le X}(1-h(p))/p\ll1$ by
\cite[Theorem 1.3(2)]{R}. In particular, at such a
threshold with $h=1$ the maximum needs no further test.
At $y=X$ one can already have cancellation for a sign of
bounded distance from one, by changing the sign on primes
above $X^{\exp(-1/2)}$ as in \cite[(1.1)]{R}.

For the second test use $\bZ=\prod_p\Z_p$ with Haar
probability. For each character $\chi$ of conductor $q$,
write $\chi=\prod_{p\mid q}\chi_p$ on the units.
Define, almost everywhere and also on positive integers,
\[
      \Theta(v)=\prod_{p\mid q}\chi_p(v_p^*),\qquad
      P_z(v)=\Theta(v)\,(f\ov\Theta\,n^{-\mathrm{i}t})(S_z(v)).
\]
Here $v_p^*$ is the unit part of the $p$-coordinate,
$S_z(v)$ uses the valuations up to $z$, and $z$ contains
all prime divisors of $q$. On integers $\Theta$ is completely
multiplicative and equals $\chi$ on units. With a possibly
smaller cutoff than in \eqref{eq:maximum}, set
\begin{align}
    z_j&=\min\big((\log X)^{1/4},\exp((\log y_j)^{1/3})\big),
                                               \label{eq:trim}\\
    P(v)&=\psi(v)\prod_j P_{j,z_j}(L_j(v)),\qquad
                   \Phi(x)=\sum_j t_j\log L_j(x) .           \label{eq:profile}
\end{align}
The function $\psi$ uses reduction modulo $M$.
These are the profinite and real data for the local
formula of \cite[Section 2]{T}. On $\bZ$ take the
norm in \eqref{eq:cube} with independent Haar base
and steps. On a real interval use Lebesgue measure on
the cube parameters divided by their admissible volume.
For $I^*=[\min I,\min I+|I|]$ write
\[
  \cR_{s,H}(\Phi)=\frac1X\sum_{x\in J_X}\sup_{I\in\cJ_H(x)}
                 \|\exp(\mathrm{i}\Phi)\|_{U^s(I^*;\R)} .
\]

\begin{thm}[Criterion for existence]\label{thm:choice}
Assume GRH. There is a choice of the weights for which
$\limsup\cN_{s,H}(A)>0$ if and only if, on some subsequence,
there are pairs of bounded conductor satisfying
\eqref{eq:conclusion} and
\begin{equation}\label{eq:three}
       \min_j\cA_j\gg1,\qquad
       \|P\|_{U^s(\bZ)}\gg1,\qquad \cR_{s,H}(\Phi)\gg1 .
\end{equation}
All characters in the criterion are primitive. One can
use these same pairs on a further subsequence in
\eqref{eq:weights}, taking
\begin{equation}\label{eq:correction}
                  T_j=t_j+\theta_j/\log y_j,
\end{equation}
where the $\theta_j$ belong to a fixed finite set.
The set may depend on bounds in \eqref{eq:conclusion}
and a lower bound on the maxima.
\end{thm}

Here and below one can extend choices off a subsequence
by using the trivial characters and zero heights when
only a positive upper limit is required.
Theorem~\ref{thm:choice} implies Corollary~\ref{cor:choice}
since \eqref{eq:correction} changes the moments in
\eqref{eq:height} by $o(1)$. For $s\ge2$ and $\psi=1$
sufficiency is already in \cite[Theorem 2.2]{R} in a form
using local support. We will describe the corresponding
simplification with arbitrary $\psi$ and explain why it
can fail in two different ways at order one.

\subsection{The two possible cancellations at order one}

For $s\ge2$ the second condition in \eqref{eq:three}
just requires simultaneous nonvanishing of positive size
at finitely many primes and compatibility with the support
of $\psi$, in the sense of Section~\ref{sec:realization}.
The last condition is automatic. For $s=1$ the second
condition concerns the modulus of a mean. For example
take one form $n$, $f=h=1$, $y=X$ and $\psi(n)=(-1)^n$.
Apart from $o(X)$ integers, $R_X(n)=1$ on $J_X$,
so no choice of weight gives a large local mean for any
$H\to\infty$. Yet without the second condition the trivial
pair would qualify. The assertion on exceptional integers
uses the prime number theorem, and their local effect
is negligible by the maximal inequality below.

At $s=1$ the last condition is still automatic if
$\limsup H/X<1$. But for $H/X\to1$ the integral over the
whole real interval can vanish even with two forms. We
give an explicit family in Section~\ref{sec:realization}.
These two obstructions are why the test retains $\psi$
and the real phase even though neither appears directly
in the distances to twists.

\subsection{A specified polynomial on every short window}

The following strengthens the conclusion for $s\ge2$.
There is no supremum over polynomial coefficients in it.

\begin{cor}[Polynomial correlations]\label{cor:witness}
Assume GRH and let $s\ge2$. Suppose some weights give
$\limsup\cN_{s,H}(A)>0$. On a subsequence we may choose
weights \eqref{eq:weights} as in Theorem~\ref{thm:choice}
and a fixed rational $\xi$ with the following property.
Write $\widetilde\Phi(n)=\sum_j T_j\log L_j(n)$.
Fix $C\ge1$. For $I\in\cJ_H(x)$ of length $l\le CH$
with $b=\min I$, write $D_b$ for the Taylor polynomial
of degree $s-1$ of $\widetilde\Phi$ at $b$.
If $H=o(X)$ then, outside $o(X)$ points $x$, for
\emph{every} such $I$,
\begin{equation}\label{eq:witness}
   \left|\E_{n\in I} A(n)e(-\xi n)
             \exp\big(-\mathrm{i} D_b(n)-\mathrm{i}\Delta_I(n-b)/l\big)\right|\gg1
                              \qquad(\Delta_I=0).
\end{equation}
For arbitrary $H$ the same conclusion holds with
\[
           \Delta_I=\widetilde\Phi(b+l)-D_b(b+l)-(2m+1)\pi
\]
for any sufficiently large fixed integer $m$.
\end{cor}

The lower bound and the exceptional set can depend on
$C$ and on the chosen $m$ when used. This applies in
particular at length exactly $H$. The converse implication
to the existence of weights with a large local norm is
immediate by cancellation of the polynomial in the cubes.
A formula for the best polynomial correlation in the case
of the completed multiplicative functions is already
available in \cite[Corollary 7.4]{E}. Our assertion here
gives a specific polynomial. We next ask how much one can
require of the weights with which one started.

\subsection{Two tests for the original weights}\label{sec:initial}

Take fixed sequences of $X,H,y_1,\ldots,y_k$ as in
\eqref{eq:parameters}, keeping the forms, aperture, period
and order fixed. Denote the ordered thresholds by
$y_{(1)}\le \cdots \le y_{(k)}$. For $Z\ge1$ say
$y\succ Z$ if $y$ grows faster than every fixed power
of $\log(10+Z)$, that is,
$\log y/\log\log(10+Z)\to\infty$.
Consider the condition
\begin{equation}\label{eq:threshold}
        y_*\succ Q,\qquad
                  y_{(2)}\succ X\quad\text{if }k\ge2.
\end{equation}
T, Theorem 2.1, uses these two thresholds for a formula
with prescribed twists when the sum of heights is allowed
to range up to $Q^s$. We now allow the twists to be
chosen \emph{after} seeing the product. Failure of a
particular prescribed formula would not decide either of
the following questions.

First, can one remove the powers and a single additive
character so that the local means approach the same
nonzero complex number at each scale? We include tests
by slowly varying weights. For a function $D$ write
\[
  \cV_H(D)=\frac1X\sum_{x\in J_X}\sup_{I\in\cJ_H(x)}
    \sup_{\|w\|_\infty+\operatorname{Var}_I w\le1}
                         |\E_{n\in I}D(n)w(n)| ,
\]
where the variation is the sum of successive absolute
differences of a complex weight on $I$.

Second, do large polynomial correlations occur on
\emph{every} window of the chosen scale through almost
all points? At order $s\ge2$ write
\[
     D_{s-1}(A,I)=\sup_{\deg P<s}
                     |\E_{n\in I} A(n)e(P(n))|
\]
for the supremum over real polynomials.

\begin{thm}[Original weights]\label{thm:original}
Assume GRH. Each of the two conclusions below is
required for every array \eqref{eq:array}, on a further
subsequence of any subsequence with
$\cN_{s,H}(A)\gg1$. The weights are unchanged.
\begin{enumerate}
\item For $s\ge1$, the following conclusion holds if and
only if \eqref{eq:threshold} holds. There are parameters
as in \eqref{eq:conclusion}, a fixed rational $\xi$
with $\xi=0$ at $s=1$, and scalars $|c_X|\gg1$ with
\begin{equation}\label{eq:original}
       \cV_H\big(A(n)e^{-\mathrm{i}\Phi(n)}e(-\xi n)-c_X\big)=o(1).
\end{equation}
Here $\Phi$ uses the selected $t_j$.
\item For $s\ge2$, the following conclusion holds if and
only if \eqref{eq:threshold} holds on every subsequence
with $H\le(1-\gamma)X$ for some fixed $\gamma>0$.
For every fixed $C\ge1$, outside $o(X)$ points $x$,
\begin{equation}\label{eq:every}
           D_{s-1}(A,I)\gg_C1
        \quad\text{for all }I\in\cJ_H(x),\quad |I|\le CH .
\end{equation}
The same criterion holds for just the length $H$
windows containing~$x$.
\end{enumerate}
When \eqref{eq:threshold} holds, the specific tests
in Corollary~\ref{cor:witness} work for the original
weights with $\Phi$ in place of $\widetilde\Phi$ at
$s\ge2$. The counterexamples to both universal assertions
are unconditional and can use $f_j=h_j=\psi=1$.
\end{thm}

For instance, take $H=\lfloor X/\log X\rfloor$ and two
sites. Even if both thresholds are $\log X$, hence much
larger than any power of $\log Q$, one can arrange a
large signal and still have a positive proportion of
windows on which every polynomial of degree $<s$ gives
little correlation. In fact with two thresholds
$\le(\log X)^C$ one can reproduce \emph{any} fixed
smooth function of $n/X$, up to a nonzero constant
factor and an error small in the local norm when
$H=X^{1-o(1)}$. This will follow from
Proposition~\ref{prop:synthesis}. For windows covering
almost the entire dyadic interval, a subinterval on which
the signal vanishes can still be tested in
\eqref{eq:original} by a weight of bounded variation.
It need not obstruct \eqref{eq:every}.

%% file: strategy.tex
\section{Why introduce a second variable?}\label{sec:strategy}

For a single bounded multiplicative function, the
obstruction at height $X^2/H^2$ for local Fourier
uniformity and an inverse theorem with a loss $H^\rho$
at power lengths appear in Matom\"aki, Radziwi\l\l\ and
Tao \cite[(6), Theorem 1.4]{MRTF}. The height $Q^s$
at every fixed order in the range
$X^\theta\le H\le X^{1-\theta}$ is obtained in
\cite[Theorems 1.3 and 1.5]{MRTTZ}. For local Fourier
estimates at shorter lengths see also
\cite[Theorem 1.1]{Walsh} and \cite[Theorem 1.3]{Pilatte}.
For affine correlations the product of the functions
already plays a role in the logarithmic and almost-all-scales
theory of Tao and Ter\"av\"ainen
\cite[Theorem 1.2 and Corollary 1.6]{TTlog},
\cite[Theorem 1.7 and Corollary 1.8]{TT}. See also
\cite[Theorems 1.2 and 1.7]{KMT}. For ordinary averages
the binary theorem \cite[Theorem 1.2]{OAI7} and
Vojdanovski's work \cite{Vhex} are especially relevant here.
For quantitative bounds with one or both functions equal
to $-1$ on all sufficiently large primes, see Hughes
\cite[Theorems 1 and 2]{Hughes}. With a free weight on
each cofactor there is no multiplicativity
assumption on that weight, even on products of distinct
large primes. A result for the three Liouville signs
at $n-a,n,n+b$, $a,b>0$, with three such weights in a
global sum is \texttt{rough\_three} in \cite{Kel}.

For two sites and moving polynomial tests, see the
profile calculations in \cite[Theorems 2.2--2.4]{PPh}
and the quantitative localization in
\cite[Theorem 1]{WPPoly}. Wu and Peng also consider
nilsequence twists of a Liouville or M\"obius pair
\cite[Theorem A and Corollary 1.1]{WPNil}. For products
of fixed multiplicative functions on affine forms they
relate cancellation on progressions to cancellation
against moving nilsequences in mean over long ranges of
logarithmic scales \cite[Theorem 1]{WPMove}. For a
restriction on the slope of local polynomial tests
against Liouville see \cite[Theorem 1.1]{PLoc}.
In Theorem~\ref{thm:original} the issue is whether
the \emph{same} cofactor weights that give a large
average allow a polynomial test on \emph{every} window
through a typical point of the dyadic interval.

We refer to Vojdanovski \cite{Vhex} as V, and to
\cite{M,R,T} as M, R and T respectively. For prescribed
parameters the local formula of \cite[Theorem 7.2]{E}
requires all the thresholds to be at least
$\exp((\log X)^\alpha)$ for some fixed $\alpha>0$.
R treats the simultaneous inverse question and T
determines the range of a local formula with prescribed
twists. In particular, R gives Theorem~\ref{thm:inverse}
if $H\le X\exp(-(\log X)^\eta)$ for any fixed $\eta>0$,
or if $H\asymp X$. The two ranges leave room for
\eqref{eq:example}. Here is the difficulty in trying to
fill that gap directly from the global results.

\subsection{One phase on the dyadic interval}

M gives a bounded conductor and height for the product
given a large global mean. In its proof one changes the
scale of a test many times. At the last scale the same
signal can be compared under two nearby dilations $d,d'$.
One averages over them, with some restrictions on their
marginal laws but with a great deal of freedom to choose
the pair using the prime values for the given $X$. In
the global sum the time cutoff changes by a small amount.
For \eqref{eq:example} a factor that is constant on each
short interval can change by order one. Restricting
$d'/d-1$ to be much smaller than $1/Q$ could force
$d'=d$ throughout the available range. There would then
be no arithmetic conclusion to draw from the comparison.

Instead of carrying such a factor through the proof, we
will retain a lower bound for a sum of powers of norms,
and obtain a comparison in mean square for \emph{each}
of the last tests. For integer translates $\ell_j$,
the resulting function has the form
\[
            B(m,a)=\prod_j C_j(m+\ell_j a),
                  \qquad m\asymp LX,\quad 1\le a\le4L .
\]
Here $L$ is a length from the last change of scale.
It is much smaller than $H$. Originally, $a$ is a product
of primes and $a\mid m$. Freeing both variables and
the increments of the cubes will take
Sections~\ref{sec:grids}--\ref{sec:comparison}.
The lower bound is for norms in $m$ alone, on blocks
of length comparable to $LH$.

\subsection{What the dilations can detect}

For the arithmetic application we want to test $B$
against
\begin{equation}\label{eq:preview}
            (m/(LX))^{\mathrm{i}t}\, W(Xa/m) ,
\end{equation}
allowing also box cuts and fixed residue classes.
The dilations preserve the argument of $W$. We allow
$W$ to come from a polynomial orbit on a nilmanifold,
with coefficients bounded by some power of $Q$.
In particular it can change substantially even on a
single block. Two different issues arise.

First, can large correlations on many individual blocks
force correlation with models of type \eqref{eq:preview}
on the full rectangle? We use the graph of comparisons
by pairs of primes from V, Part A, with a polynomial test
in two variables at each vertex. The horizontal coordinates
can contain both a logarithmic term and arbitrary
polynomials in the invariant ratio. We use the scalar
comparison lemmas of V and keep every power of the ratio
that occurs. A refinement of the blocks allows us to
remove these terms by lowering the nilpotency step, using
a common polynomial orbit in the ratio. The local means
which remain are treated by Mellin transformation in $m$.
The arithmetic information comes from the concentration
of the transform around a single height.

Second, the refinements in this procedure make the height
bound much worse than $O(Q^s)$. We will show that all nonnegligible
transforms, even for different tests and different
powers of $Q$ as frequency cutoffs, have a common
center $\tau$. We can therefore project at just one
height. After subtraction of the projection the full
transform is small in mean square in each band. This
rules out the individual local tests on the difference.
For the projection itself we go back to the original
cubes. With $u=Xa/m$ and increments $v_j=Qd_j/m$ the
logarithmic part in the cube is
\[
             t\sum_{\nu}(-1)^{|\nu|}
                           \log(1+\nu\cdot\mathbf v/Q).
\]
Its first term has size $|t|/Q^s$ in the coefficients.
All the other polynomial orbits from \eqref{eq:preview}
are constant in $\mathbf v$ at $u=0$. We use this
algebraic distinction to exclude high logarithmic
frequencies, even though the integral need never visit
$u=0$. It follows that the common center must have
$|\tau|\ll Q^s$. At this height the earlier Mellin
argument gives exactly
\eqref{eq:common}.

This accounts for the different uses of uniformity in
the proof. The loss in the order of a joint norm on
the rectangle will be harmless. We never raise the
order of the original cubes when using them to measure
a logarithmic height. The proof combines the exterior
observations and changes of scale from V, \cite{P} and
M with the prime comparison and the two distinct tests
for \eqref{eq:preview} above. Our use of GRH in the
argument for the missing range will be in
Section~\ref{sec:arithmetic} and in inputs identified
below. The proof of the choice theorem is in
Sections~\ref{sec:realization}--\ref{sec:necessity}.
We return to the original weights in
Sections~\ref{sec:given} and~\ref{sec:synthesis}.

%% file: reduction.tex
\section{The range and the dilation rule}\label{sec:reduction}

By R, Theorem 2.2, it suffices to prove \eqref{eq:common}.
Suppose this fails along a sequence with the stated lower
bound in Theorem~\ref{thm:inverse}. Here and below failure
of existence with bounded constants is realized by taking
a sequence failing successively larger fixed bounds.
Extract a subsequence on which
\begin{equation}\label{eq:slow}
       Q\to\infty,\qquad y_*\le(\log X)^C,\qquad
                         \log y_*/\log\log Q\to\infty
\end{equation}
for a fixed $C$. Indeed each other alternative on a
subsequence is covered by R, Theorem 2.2, including the
case where every threshold exceeds every fixed power
of $\log X$ eventually. Set $y=\min(y_*,(\log X)^{1/4})$.
Mertens' theorem bounds the squared distance lost above
$y$ by $O_C(1)$. Hence
\begin{equation}\label{eq:scales}
 y\to\infty,\quad y\le(\log X)^{1/4},\quad
 \log\log Q=o(\log y),\quad \log Q=(\log X)^{o(1)},\quad
 H=X^{1-o(1)} .
\end{equation}

\subsection{Subdividing intervals}

We record two facts used several times. The number of
integer cubes of order $s$ on an interval of length $b$
is $c_s b^{s+1}+O_s(b^s)$ with $c_s>0$, by comparison
with volume. The base and steps form a polytope, with
a fixed finite set of faces after scaling. A given position
at any one vertex carries at most an $O_s(1/b)$ fraction
of those cubes. Thus the change in the $d_s$-th power
of the norm of a bounded function under a bounded
perturbation costs at most a constant times the mean
absolute perturbation. We use the triangle and mixed
cube Cauchy--Schwarz inequalities on intervals by extending
by zero in a cyclic group of size $2^{s+5}b$ and dividing
by the norm of the interval indicator. All supported
cubes lift to integer cubes, by lifting the base and
its neighbors and then using the size bound.

For $|V|\le1$ and $1\le b\le|J|$ one has
\begin{equation}\label{eq:paving}
   \|V\|_{U^s(J)}^{d_s}\ll_s
     \frac1{|J|}\sum_{I\subset J,\ |I|=b}\|V\|_{U^s(I)}
                                  +\frac b{|J|}.
\end{equation}
This is R, (12.4), from \cite[(6.7)]{E}. Partition at
length $b$ with arbitrary offset. Cubes meeting either
end piece cost $O_s(b/|J|)$. For a choice of full blocks
at the base and its $s$ neighbors there are $O_s(1)$
choices for the others. Translate each variable by the
corresponding block origins for the base and the steps,
and use the mixed cube inequality with zero extensions
on a common group of size $2^{s+5}b$. The resulting sum
is bounded by $O_s(b^{s+1})$ times the norm on the base
block. Average over offsets to get \eqref{eq:paving}.

Take $b=\lfloor\eta H\rfloor$ with $\eta>0$ sufficiently
small and fixed. The first term of \eqref{eq:paving}
for $J\in\cJ_H(x)$ is at most a constant times the
discrete centered maximal function at $x$ of the list
of sliding norms indexed by their starts, extended by
zero. By the $\ell^2$ maximal inequality and Jensen's
inequality the average square of the sliding norms is
bounded below. Thus $\gg X$ starts give large norms.
Greedy selection gives $\gg Q$ disjoint such blocks.
We can discard blocks meeting a sufficiently small
fixed neighborhood of either end in the coordinate $n/X$,
since $\eta Q^{-1}\to0$.

For a family $\mathcal I$ of such disjoint blocks let
\[
        \mathcal S(V;\mathcal I)=
            \frac1Q\sum_{I\in\mathcal I}\|V\|_{U^s(I)}^{d_s}.
\]
We use families with common length comparable to $H$.
This expression is bounded for bounded $V$ and changes
by $O(X^{-1}\sum |V-V'|)$ under bounded perturbations.
Its $d_s$-th root satisfies the triangle inequality.

\subsection{Passing to a common slope}

We follow M, Section 2, with $\mathcal S(A;\mathcal I)\gg1$
in place of a correlation. The vertex bound implies a
lower bound for the mean modulus on the full interval.
For each $j$ this also gives a lower bound for the mean
of $|f_j(S_{y_j}(u))|$ on a covering prefix $u\le C'X$,
by injectivity. Consequently
\[
               \sum_{p\le y_j}\frac{1-|f_j(p)|}p\ll1 .
\]
Indeed the sum of $(1-|f_j(p)|)\ind_{p\parallel u}$ over
$p\le\min(y_j,X^{1/4})$ has variance at most its mean
plus $o(1)$ by counting pairs of divisibilities. Its
negative exponential majorizes the modulus. Use Chebyshev's
inequality and the bounded reciprocal mass of the omitted
primes.

At each site incorporate the primes above $y$ in the
cofactor weight. Put the primes up to a large fixed
$W_0$ in $\psi$, truncating valuations at a sufficiently
large fixed cap. At $W_0<p\le y$ take independent unit
phases of means $f_j(p)$, independently across sites.
Extend completely multiplicatively with value one at
other primes, obtaining $\omega_j$. Use these functions
on $S_y$ instead. The expected product restores the
old one away from the exceptional large valuations and
multiples of $p^2$ on the respective forms. By counting
on the covering prefix, the total exceptional density can
be made arbitrarily small. The preceding triangle and
perturbation inequalities give a positive proportion of
realizations with $\mathcal S$ bounded below. The expected
squared distances from $\omega_j$ to $f_j$ at $y$ are
bounded, since $1-|f_j(p)|^2\le2(1-|f_j(p)|)$ above $W_0$.
Keep a realization with all distances bounded and a lower
bound for $\mathcal S$. By the triangle inequalities for
$\cD$, failure of the product assertion persists.

Let $A_*$ be a common multiple of the slopes. Multiplying
each argument by $A_*/a_j$ costs only a fixed unit
factor at that site, since these integers are $y$-smooth.
Use $n'=A_*n$ followed by a fixed integer translation
so the resulting integer shifts $\ell_j$ are all nonzero.
Include the progression condition in the periodic weight.
On the interval spanning the image of a block use zero
outside this progression. Every cube contributing lifts
from the original interval and the cube counts differ by
a bounded factor. Moving endpoints by $O(1)$ if needed
has negligible cost. Rescale $X,H$ by $A_*$ and rename
the parameters, leaving $Q$ unchanged.

We have now reduced the problem to disk-valued arrays
$u_j$ on positive integers and completely multiplicative
phases $\omega_j$ such that
\begin{align}
   u_j(pn)&=\omega_j(p)u_j(n)\qquad (p\le y),                 \label{eq:exact}\\
   \mathcal S\left(\psi(n)\prod_j u_j(n+\ell_j);
                            \mathcal I\right)&\gg1,          \label{eq:signal}
\end{align}
where the $\ell_j$ are distinct nonzero integers, $\psi$
has fixed period $M$ (possibly enlarged) and all the blocks
are a distance $\gg X$ from the ends of $J_X$.
With $\omega=\prod_j\omega_j$, choose $B_X\to\infty$
sufficiently slowly that
\begin{equation}\label{eq:fail}
 \inf_{\cond(\chi)\le B_X,\ |t|\le B_X Q^s}
                   \cD(\omega,\chi n^{\mathrm{i}t};y)^2\ge B_X ,
\end{equation}
using primitive characters. We seek a contradiction.

%% file: arithmetic.tex
\section{Choosing a height before the divisors}\label{sec:arithmetic}

Let $R,U\to\infty$ satisfy
\begin{equation}\label{eq:budget}
\begin{gathered}
 R\le\min\big((\log\log y)^{1/10},\sqrt{\log Q}\big),\qquad
 U=(\log y)^{1-o(1)}=o(\log y),\\
 \log\log R+\log((\log y)/U)=o(B_X),\qquad \log\log Q=o(U).
\end{gathered}
\end{equation}
We will choose them in Sections~\ref{sec:observations}
and~\ref{sec:lifting}. For a probability $\mu$ of finite
support on positive integers set
\[
       \Gram(\mu)=\E_{d_1,d_2\sim\mu}\gcd(d_1,d_2)
             =1+\sum_{b\ge2}\varphi(b)\Prb_{d\sim\mu}(b\mid d)^2 ,
\]
where the two draws are independent. Call a pair $d,d'$
admissible if each marginal $\mu$ is supported on
numbers at most $e^{U/2}$ with all prime factors greater
than $2R$, satisfies $\Gram(\mu)=1+o(1)$, and
\begin{equation}\label{eq:admissible}
       d'/d\longrightarrow1\text{ in probability},
       \qquad\Prb(d'\equiv d\bmod b)\longrightarrow1
                                            \quad(b\text{ fixed}).
\end{equation}
No independence between $d$ and $d'$ is required.

For the application we may have a large Mellin transform
only in mean square over heights. We need a common height
even for pairs which may be chosen \emph{using} that height.
Such pairs may depend on the entire probability law,
but must be drawn independently of a sample from the law.

\begin{lem}\label{lem:tight}
Assume GRH. Let $\sigma_X$ be a probability on
$[-A Q^D,A Q^D]$ for fixed $A,D>0$. Suppose for every
admissible pair, independent of $t\sim\sigma_X$,
\begin{equation}\label{eq:randomt}
          \E_{t,d,d'}|\omega(d)d^{-\mathrm{i}t}-
                       \omega(d')(d')^{-\mathrm{i}t}|^2=o(1)
\end{equation}
also on every subsequence. Then for any median $\tau_X$
of $\sigma_X$,
\[
       \lim_{C\to\infty}\limsup_X
                    \Prb(|t-\tau_X|>C)=0 .
\]
Equation \eqref{eq:randomt} holds also with $\tau_X$
in place of $t$. In particular, if $|\tau_X|\ll Q^s$,
the hypotheses are incompatible with \eqref{eq:fail},
regardless of $D$.
\end{lem}

\begin{proof}
First observe that for any $D_1,A_1$ fixed and
$T_0\to\infty$ we can choose an admissible pair of
primes $p,p'$ with
\begin{equation}\label{eq:primetest}
           \E(p/p')^{\mathrm{i}v}=o(1)
                \qquad(T_0\le|v|\le A_1 Q^{D_1}).
\end{equation}
Choose $V\to\infty$ such that
$\log\log Q+\log R=o(V)$ and $V=o(U)$.
Use all full dyadic intervals $[P,2P)$ between
$e^V$ and $e^{U/3}$. Their total reciprocal prime mass
$D_0$ tends to infinity by Mertens' theorem.
Subdivide each dyadic interval in logarithmic coordinates
into equal cells of length comparable to $\rho\downarrow0$,
and each cell into classes modulo a slowly growing
factorial $b$, with all its prime factors $\le2R$.
Choose the cell and class with probability proportional
to their reciprocal prime mass. Within this choice take
independent primes of weights proportional to $1/p$.
Each marginal gives mass $1/(pD_0)$ to each prime used,
so $\Gram-1\le1/D_0$. This gives admissibility.

For fixed $\rho,b$, the conditional mean of $p^{\mathrm{i}v}$
is $O(1/(\rho|v|))+o(1)$ uniformly in the indicated range.
Indeed apply R, (7.1), with ambient parameter
$\max(P,Q)$, by characters and partial summation with
weight $1/p$. The error before normalization is
$O_{b,D_1,A_1}(P^{-1/2}\log^4(2PQ))$, negligible even
relative to $1/\log P$ by the lower bound on $V$.
The main term on an interval $J$ in a unit class is
$\varphi(b)^{-1}\int_J x^{\mathrm{i}v}\dd x/(x\log x)$.
Normalize by the same estimate at $v=0$ and integrate
by parts in $\log x$. Now take $\rho,b$ varying sufficiently
slowly, with $\rho T_0\to\infty$. The conditional mean
in \eqref{eq:primetest} is the squared modulus of the
preceding one.

Take independent $t,t'$ with law $\sigma_X$. By
\eqref{eq:randomt} and the unit moduli,
\[
         \E_{t,t',d,d'} |1-(d/d')^{\mathrm{i}(t-t')}|^2=o(1).
\]
If $t-t'$ were not tight, it would have modulus at
least some $T_0\to\infty$ with probability bounded below
on a subsequence. On this event \eqref{eq:primetest}
makes the inner expectation $2+o(1)$, a contradiction.
Each tail probability of $t-\tau_X$ is bounded by twice
the corresponding tail probability of $t-t'$, by taking
$t'$ on the other side of the median. Thus
$(t-\tau_X)\log(d'/d)\to0$ in probability for every
admissible pair. Boundedness gives the assertion at
$\tau_X$.

For the last conclusion apply the arithmetic implication
in M, Section 3, to the completely multiplicative phase
$\omega(n)n^{-\mathrm{i}\tau_X}$. Its premise is the conclusion
of M, Proposition 2.1, namely M, (2.9), in the range of
M, (2.6)--(2.8). This follows by Cauchy--Schwarz from
the assertion at $\tau_X$. M imposes in addition divergence
in probability of both divisors and a condition on the
masses of unit intervals of their logarithms, so the
pairs needed there are included here. The proof in M
uses no hypothesis on the original sum once (2.9) holds.
For $|\tau_X|\ll Q^s$, M, (3.1), holds with $B_X/2$ by
\eqref{eq:fail}, since $|\tau_X|\le A Q^s$, and the
required bound M, (2.6), holds by \eqref{eq:budget}.
The contradiction in that section applies.
\end{proof}

%% file: grids.tex
\section{Two ways of removing divisibility conditions}\label{sec:grids}

We call $K_d(n)=d\ind_{d\mid n}$ a divisibility mark.
On Haar residues on $\bZ$, the variance of
$\E_{d\sim\mu} K_d$ equals $\Gram(\mu)-1$. If we have
to mark \emph{all} coordinates by the same $d$, the
second moment instead involves a power of the gcd. We
give two different arguments for removing such marks.
In the first the integer $d$ is small relative to the
side of a box and the test is fixed before $d$. In the
second $d$ is a prime comparable to the side and can
occur in the test.

\subsection{Conventions for polynomial tests}

Use the conventions of M, Section 4, and V, Part A.I.
Our nilmanifolds are $G/\Gamma$ for connected simply
connected nilpotent Lie groups $G$ and cocompact lattices
$\Gamma$, with normalized Haar measure, rational Mal'cev
bases and the associated quotient metrics. Bounded
complexity allows fixed bounds for dimension, degree,
rational data and Lipschitz norms. After choice of bases
this gives only finitely many spaces, and finite uniform
nets of observables at every fixed accuracy. A word is
$F(g(\mathbf n)\Gamma)$, where $|F|\le1$, $F$ is
Lipschitz and $g$ is polynomial. We use either a connected
rational filtration starting at $G_0=G_1=G$, ending at
the identity and satisfying $[G_i,G_j]\subset G_{i+j}$,
or just a bound for ordinary degree in exponential
coordinates. A bound of the latter kind permits use of
a filtration of bounded degree by repeating levels of
the lower central series \cite[Lemma 6.7]{GT}. In
detail, passage from exponential to Mal'cev coordinates
is polynomial. Repeat each positive layer at least as
many times as the largest resulting coordinate degree,
so that all coordinates are allowed at every degree
that occurs. All group
operations in these coordinates are polynomial by the
finite Baker--Campbell--Hausdorff formula. We allow
affine integer restrictions and products on product spaces.

A wave is a word with an interval cut and a constant
phase. On an interval a test of cost $K$ lies in $K$
times the closed convex hull of zero and the waves on
a fixed list of spaces and observables. At length $b$
impose this separately on each aligned block $b n+[b]$,
where $[b]=\{0,\ldots,b-1\}$. No agreement between
blocks is needed. We specify costs separately from
pointwise bounds. On a box of several variables allow
box cuts in place of interval cuts.

At fixed complexity a list of waves on an interval of
length $b$ with fixed observables has a uniform net of
size $b^{O(1)}$ at accuracy $b^{-1}$, as in M, Section 4.
Indeed the Taylor coefficients can be reduced to compact
sets by successive right multiplications by lattice
polynomials. The resulting coordinate polynomials and
their derivatives with respect to the coefficients have
polynomial growth. At any fixed accuracy a cost-bounded
test has a net with log size $O(\log^2(2b))$. Draw
$O(\log(2b))$ waves or zeros independently from the
convex combination and average, using the exponential
tail bound for bounded independent variables and a union
bound over the positions. The implicit constant may depend
on the accuracy and the cost.

\subsection{Small steps}

\begin{lem}\label{lem:grid}
Let $b\to\infty$ and fix a dimension $l$. Let $A$ be a
word of bounded complexity on an integer box $\mathcal B$
of sides $O(b)$, possibly times an indicator of a class
of bounded modulus. For a law supported on $d\le b^{o(1)}$
assume
\[
   \Prb((d_1,d_2)>1)=o(1),\qquad
   \Prb((d,c)>1)=o(1)\quad(c\text{ fixed})
\]
for independent copies $d_1,d_2$. Then
\begin{equation}\label{eq:grid}
 \E_d\sup_{\mathbf a\bmod d}
   \left|\frac1{b^l}\sum_{\mathbf n\in\mathcal B}
        A(\mathbf n)(d^l\ind_{\mathbf n\equiv\mathbf a\bmod d}-1)
   \right|=o(1).
\end{equation}
The estimate holds also for bounded cost, uniformly for
tests chosen before the draw of $d$. One can include a
supremum over subboxes.
\end{lem}

\begin{proof}
Translate to $[0,Cb]^l$ with fixed $C$. Subboxes can
be discretized at fixed accuracy since the contribution
of a strip of width $\epsilon b$ is $O(\epsilon+d/b)$.
It suffices by convexity and extraction to prove the
claim for words, with fixed space and modulus and with
observables converging uniformly.

We use the following form of \cite[Lemma 5.1]{P} in
$l$ variables. After extraction, on each class of a fixed
modulus the word is
\[
             F^*(\mathbf n/b,g_b(\mathbf n)\Gamma^*)+o(1)
\]
uniformly on compact boxes in $\mathbf n/b$. Here $F^*$
is continuous and the orbit in the new space is totally
equidistributed at scale $b$, meaning Haar distributed
on every fixed box of positive volume in these coordinates
and every fixed residue class. The orbit may be a point.
For clarity we describe the dimension induction.
On failure of total equidistribution take a cube of
comparable side in the offending box and class by subdivision.
Green and Tao \cite[Theorem 8.6]{GT}, with the correction
\cite[Section 3]{GTerr} for equal sides, give a nonzero
horizontal character of bounded size. We use its real
lift, a homomorphism on $G$ integral on $\Gamma$. Every
binomial coefficient of positive total degree $j$ of
the composed polynomial in the cube variables is within
$O(b^{-j})$ of an integer. Returning to monomials and
undoing a fixed step and translation of size $O(b)$
changes the integers to rationals of bounded denominator
and keeps the same error orders, by expansion.

Take the primitive lift $\xi$, with $\xi(\Gamma)=\Z$.
Write $\xi(g)=U+V$ with $U$ polynomial bounded on
the rescaled box and $V$ polynomial with bounded
denominator, rounding the constant as well. Choose
$\gamma\in\Gamma$ with $\xi(\gamma)=1$. Write
$g=\gamma^U g_0\gamma^V$ with $g_0$ in $\ker\xi$.
This is a connected rational subgroup of smaller
dimension. On each class of a fixed modulus $V$ has
fixed fractional part $\beta$ after extraction, so
\[
          g\Gamma=\gamma^{U+\beta}
                       (\gamma^{-\beta}g_0\gamma^\beta)\Gamma .
\]
The first factor converges as a function of the scaled
variables upon extracting convergent scaled coefficients.
The second is polynomial in the subgroup with its induced
lattice. Induction gives the asserted form, allowing
continuous dependence of the observable on the scaled
variables throughout. This proof uses the equal-side
result in dimension $l$ only.

It remains to preserve equidistribution on subgrids in
probability, at each fixed tolerance. Work first in the
integer coordinates of a fixed class, using coprimality
with its modulus. A subgrid has step $d$ in these
coordinates, and the original total equidistribution
still holds. A failure with probability bounded below
on cubes of side comparable to $b/d$ would again give,
for a bad family of $d$ of probability bounded below,
a common nonzero horizontal character of bounded size.
Let $P$ be its real polynomial in the class coordinates.
For each bad $d$ there is a vector $\mathbf r_d$ of size
$O(b)$ such that each monomial coefficient of positive
order $j$ of $P(\mathbf r_d+d\mathbf n)$ is within
$O((d/b)^j)$ of a rational of a common bounded denominator
$D$.

Take two coprime members $d_1,d_2$ of the family using
the hypothesis on independent copies. At top degree $j$
each coefficient of $P$ has approximations within
$O(b^{-j})$ of rationals with denominators dividing
$D d_1^j$ and $D d_2^j$ respectively. These rationals
coincide since the product of denominators is $b^{o(1)}$.
The denominator thus divides $D$. Subtract the entire
top degree. Its rational part after substitution still
has bounded denominator, and the error at each order
$h\le j$ is $O((d/b)^h)$ since $\mathbf r_d=O(b)$.
Continue to degree one. On a fixed class and a sufficiently
small cube of fixed positive relative side, the horizontal
character now has mean of modulus bounded below, since
the variation of the error polynomial can be made small
there. This contradicts total equidistribution.

Use a fixed fine subdivision of the continuous variables,
and cubes of comparable sides in each subgrid, leaving
strips of arbitrarily small relative volume. Riemann
summation and the equidistribution just proved give the
same integrals on the subgrids and in the original box.
The estimate on strips is uniform in the residues, so
this proves \eqref{eq:grid}.
\end{proof}

The sequential formulation gives uniform estimates when
$\log d/\log b$ on the support and the collision probability
have deterministic upper bounds tending to zero and all
prime factors have a deterministic lower bound tending
to infinity. For instance $\Gram-1\le1$ and prime factors
greater than $2R$ imply a collision probability at most
$1/(2R)$.

\subsection{Steps comparable to the side}

Take primes $p\asymp P$, $P\to\infty$,
$P\le(\log X)^{1/4}$, with probabilities
$\rho_p\ll(\log P)/P$. In a box in $l$ coordinates
of lengths at least $X^{1-o(1)}$, use aligned blocks
$\mathbf x+[\lambda]^l$ for a power of two $\lambda$
with $P\ll\lambda\le P^2$. Ignore the incomplete ends.
Suppose the arrays $D_{\mathbf x,p}(\mathbf v)$,
$\mathbf v\in[\lambda]^l$, are bounded by a constant.
At each fixed uniform accuracy suppose they are determined
for \emph{all} the primes at once by a record with
$o(P/\log P)$ log cardinality, and the residue of
$\mathbf x$ modulo a fixed integer. A record may be
chosen using all the divisibilities. For any coefficients
$|\alpha_p|\le1$ common to the blocks,
\begin{equation}\label{eq:primemark}
 \E_{\mathbf x}\left|\frac1{\lambda^l}
     \sum_{\mathbf v\in[\lambda]^l}\sum_p\rho_p\alpha_p
       (p^l\ind_{p\mid\mathbf x+\mathbf v}-1)
                                 D_{\mathbf x,p}(\mathbf v)\right|=o(1),
\end{equation}
where divisibility holds in every coordinate.

Indeed, with a fixed record and fixed residue, sample the
remaining residues of $\mathbf x$ independently and
uniformly modulo each $p$. Each centered block average
for $p$ has expectation zero and is bounded, since
there are at most $(1+\lambda/p)^l$ hits. They are
independent. Hoeffding's inequality bounds the expectation
of the maximum over $J$ records by
$O((\log(2J)\sum_p\rho_p^2)^{1/2})=o(1)$. Counting
block starts gives this independent law up to $o(1)$
in total variation by the Chinese remainder theorem,
since $\lambda$ is coprime to the primes and their product
is $\exp(O(P))=X^{o(1)}$. The same counting of hits allows
uniform approximation, giving \eqref{eq:primemark}.
In particular we can take one phase for each prime to
align the total sums over blocks.

An example is a product of evaluations at
\begin{equation}\label{eq:markedforms}
               m+\nu\cdot\mathbf v+\ell_j p,\qquad
                         \nu\in\{0,1\}^s,
\end{equation}
in blocks of the $s+1$ variables $m,\mathbf v$. Here and
below the $\mathbf v$ in this display denotes cube steps.
It suffices to record words on a bounded number of
adjacent blocks of length comparable to $\lambda$ around
the origin of each vertex and their offsets, for each site.
At bounded cost this uses log cardinality
$O(\log^2(2\lambda))$. The same applies after restricting
arrays at a proportionally longer length by an integer
dilation. We will also use lists with the larger allowed
log cardinality $o(P/\log P)$.

When the domain in the large variables is a polytope with
a bounded number of fixed face directions in a box of
comparable sides, subdivide the large box at fixed
relative precision into smaller boxes. Boundary boxes
of relative volume $O(\epsilon)$ cost $O(\epsilon)+o(1)$,
also with a mark, by counting multiples of $p$ separately
in each coordinate. We may then let $\epsilon$ decrease.
This argument is uniform in the translations of the
large box and of the faces.

%% file: transfer.tex
\section{The rectangle to be constructed}\label{sec:transfer}

We state the transfer in a form that will allow both local
tests, chosen separately on many intervals, and one test
on the whole rectangle. The level index $i$ introduced here
will have a specified distribution. We use upright
$\mathrm{i}$ for the imaginary unit. We keep the distribution
even after proving a comparison in mean. Otherwise the
functions on the rectangle could depend on the law being
compared.

\begin{prop}\label{prop:transfer}
Assume \eqref{eq:scales}, \eqref{eq:exact} and
\eqref{eq:signal}. Given $B_X\to\infty$, there are on
a subsequence $R,U$ as in \eqref{eq:budget}, a random
integer $i$ and powers of two $K,N=2^i,L=KN$ such that
uniformly on the support
\[
       \log K+U=o(\log N),\qquad L\le y^{1/100}.
\]
There are disk-valued tests $C_j=C_{i,j}$ supported on
$[LX/2,6LX]$ with the properties below. Put
\[
          Z=LX,\qquad B_i(m,a)=\prod_j C_j(m+\ell_j a).
\]
\begin{enumerate}
\item For some fixed $\epsilon>0$ and $w=\lfloor\epsilon LH\rfloor$
use full consecutive blocks $I$ of length $w$ covering
$[Z/3,7Z]$ up to two incomplete ends. Then
\begin{equation}\label{eq:direction}
 \E_i\frac1Q\sum_{I}\sum_{r\bmod M}\frac1L\sum_{1\le a\le4L}
    \left\|\ind_{m\equiv r\bmod M} B_i(m,a)\right\|_{U^s(I)}^{d_s}
                                                   \gg1 .
\end{equation}
\item For any admissible pair $d,d'$ independent of $i$,
\begin{equation}\label{eq:comp}
 \E_{i,d,d'}\sum_{n\ge1}
   \frac{|\ov{\omega_j(d)} C_j(dn)-
                    \ov{\omega_j(d')}C_j(d'n)|^2}{n}=o(1).
\end{equation}
For each $\delta$ in a fixed sequence of positive widths
tending to zero, there are $\delta'\to\delta$ for which
the following variant holds. Keep the support and $\Gram$
conditions, replacing \eqref{eq:admissible} by the condition
that $\log_2 d,\log_2 d'$ are in the same cell of length
$\delta'$ of a grid chosen independently of $i$. The
bound is then $O(\delta)+o(1)$ with implied constant
independent of $\delta$.
\item On aligned blocks of length $L$ the tests have
bounded cost with lists allowed to grow sufficiently
slowly for the following uniform use of Lemma~\ref{lem:grid}.
On boxes in $(m,a)$ of sides $O(L)$ one can use
$A=B_i$ times any word of fixed bounded complexity
and any class of bounded modulus. Take steps $d\le e^U$
with prime factors greater than $2R$ and independent-copy
collision probability at most $1/R$.
\end{enumerate}
The same assertions hold on every further subsequence.
\end{prop}

The pair in \eqref{eq:comp} is independent of the \emph{draw}
of $i$, but may use the data of all the levels. Part 3
is uniform even if the law on a box is specified separately
for each $i$. Below we give preparations common to the two
uses of the argument with a prime of size comparable to
the block length.

\subsection{Subdivision after a dilation}

Suppose $d\asymp D$ is a positive integer prime to $M$
and that
\begin{equation}\label{eq:pre}
 \mathcal S(\psi(n)A_d(dn);\mathcal I)\gg1
\end{equation}
with bounded arrays, possibly in expectation over parameters
including $d$. Tile a covering interval in $m=dn$ by blocks
$I$ of length $w_0=\lfloor\epsilon D H\rfloor$, with
$\epsilon$ sufficiently small and fixed. Assume the covering
interval has length $O(DX)$ and contains all the relevant
images away from its incomplete ends. Let
$J_{I,d}=\{n:dn\in I\}$. Then, in the same sense,
\begin{equation}\label{eq:repave}
       \frac1Q\sum_I\sum_{r\bmod M}
       \|\ind_{dn\equiv r\bmod M}A_d(dn)\|_{U^s(J_{I,d})}^{d_s}
                                                        \gg1.
\end{equation}
Indeed in each original block discard the two partial pieces
of total relative length $O(\epsilon+1/H)$, with this same
cost for the power of the norm. The norm on the original
block $J$ of the remaining sum is at most
\[
    \sum_{J_{I,d}\subset J}
       O_s\big((|J_{I,d}|/|J|)^{(s+1)/d_s}\big)
                    \|\psi(n)A_d(dn)\|_{U^s(J_{I,d})}
\]
by zero extension and the cube counts. The number of
pieces is bounded after fixing $\epsilon$. Split the
period into classes of $dn$ by the triangle inequality,
raise to $d_s$ and include all blocks. Positivity permits
these operations also in expectation.

Write $d=bp$ with $p$ prime, and $I_b=\{z:bz\in I\}$.
In the cube of \eqref{eq:repave} use variables $m=pn$
and $\mathbf v$ equal to $p$ times the old steps. This
gives, up to a uniform $o(1)$,
\begin{equation}\label{eq:marked}
 \E_{\square_s(I_b)}
    p^{s+1}\ind_{p\mid m,\mathbf v}
    \prod_\nu\conj^{|\nu|}\!
       \left(\ind_{b m_\nu\equiv r\bmod M}A_{bp}(b m_\nu)\right),
           \qquad m_\nu=m+\nu\cdot\mathbf v .
\end{equation}
Here $\square_s$ denotes the uniform set of cube parameters.
The normalization follows from the ratio of the two cube
counts since $|I_b|/p\asymp H\to\infty$. Notice that
the same $p$ divides the base and all steps.

\subsection{Removing the prime}

We give the two applications of a single calculation.
Assume $p\asymp P\le(\log X)^{1/4}$, $P\to\infty$,
and at fixed $b$
\[
                   A_{bp}(bm)=\prod_j D_j(m+\ell_j p)
\]
for bounded arrays $D_j$ independent of $p$. In each use
$|I_b|\asymp PH$ and the records for \eqref{eq:markedforms}
are as in \eqref{eq:primemark}. Take a law of $p$ with
masses $O((\log P)/P)$ independent of $I$ given the
other parameters. By \eqref{eq:primemark}, applied on
the cube polytope with $\lambda\asymp P$, we can delete
$p^{s+1}\ind_{p\mid m,\mathbf v}$ in the prime average
of \eqref{eq:marked}. The classes of the vertices require
only fixed residues. All the cube expressions after
deletion are again nonnegative at fixed $p$.

A lower bound in \eqref{eq:repave} therefore implies
one with the prime average replaced by
$P^{-1}\sum_{p\in J'}\Lambda(p)$ acting on the resulting
expressions, where now $p$ runs over integers and $J'$
is a fixed relative subinterval of $[P,2P]$ covering
the prime band. Here $\Lambda$ is the von Mangoldt
function. This follows by domination including the
nonnegative contributions from higher prime powers.
In this last average we may replace $\Lambda$ by
\[
      \Lambda_z(n)=\prod_{q<z,\ q\ {\rm prime}}
                      (1-1/q)^{-1}\ind_{q\nmid n}
\]
to an arbitrarily small fixed error for sufficiently
large fixed $z$ and then large $P$.

Indeed by Tao and Ter\"av\"ainen \cite[Theorem 1.4]{TTprime}
in the form M, (4.11),
\[
    \lim_{z\to\infty}\limsup_{P\to\infty}
      \|\Lambda-\Lambda_z\|_{U^t([1,\lfloor P\rfloor])}=0
                                              \qquad(t\ge2).
\]
Here and in the next application we can use
$t=k d_s+s+10$. Cut the variables $m,\mathbf v$ into
boxes of side comparable to $P$. Boxes meeting the
boundary cost $o(1)$ using $H\to\infty$, the prime number
theorem and boundedness at fixed $z$. Inside the boxes
translate to the origin. Expand the classes in characters,
writing any character of $m_\nu$ as one of $m_\nu+\ell_1 p$
times one of $p$. Other than the $p$ variable the forms
are now those in \eqref{eq:markedforms} and the coordinate
cuts in $m,\mathbf v$. Each is independent of $p$ as a
linear form, that is, not proportional to $p$.

Use the generalized von Neumann inequality as in M,
Section 4. Work over a prime field of size between $CP$
and $2CP$ with $C$ a sufficiently large fixed constant,
extending by zero on the required ranges. Constant
translations go inside the single functions. For each
other form translate by a vector fixing it and increasing
the distinguished form by one, with an independent scalar
step, and use Cauchy--Schwarz. This removes that factor
and its earlier translates, introducing a new difference.
Thus one obtains the Gowers norm of the distinguished
factor at order at most $t$ and can raise the order to
$t$ by monotonicity. No bound in supremum norm for this
factor is used. Counting normalizations cost a fixed
constant. For $p$ distinguished use a difference of
prefixes for $J'$ and lift supported cubes to integers.
The linear phase on $p$ has no effect. This proves the
replacement.

There are two ways to continue.
\begin{enumerate}
\item We can bound $\Lambda_z$ pointwise and obtain a lower
bound with the unweighted sum over integers in $J'$ divided
by $P$, since each cube sum is nonnegative.
\item Suppose instead one of the $D_j$ is a difference
small in $U^t$ on average on aligned blocks of length
$P$ (with $P$ integral). Apply the same inequality with
one occurrence of this difference distinguished, leaving
$\Lambda_z$ bounded. The forms in \eqref{eq:markedforms}
are pairwise nonproportional since the $\ell_j$ are distinct.
None is proportional to a coordinate cut since
$\ell_j\ne0$. Each box costs at most a constant depending
on $z$ times the sum of $U^t$ norms of this difference
on the bounded number of aligned blocks it meets. Indeed
use a zero extension of the entire blocks on the large
field. The other cuts already restrict evaluation to the
required range, so these entire blocks may be retained.
We check the multiplicity in this averaging below.
\end{enumerate}

%% file: observations.tex
\section{The first observations of the arrays}\label{sec:observations}

We begin the proof of Proposition~\ref{prop:transfer}.
For the tests carried across the changes of scale we
use exactly the minimizers from M, Section 4. We explain
what is imported and how to keep \eqref{eq:signal} in
this choice. In this section the parameter $R$ is a
power of two, and the prime $r$ is uniform on $[R,2R)$.
For the harmonic inner product and norm write
\[
       \ip{F}{G}_{\har}=\sum_{n\ge1} F(n)\ov{G(n)}/n,\qquad
                  \|F\|_{\har}^2=\ip F F_{\har}.
\]
We use the pairings when at least one entry has finite
support. Put $I_0=[RX,4RX]\cap\Z$ and
$W(n)=\E_r K_r(n)$.

\subsection{The two approximations from M}

Pass to joint limits, extracting the phases at all fixed
integers first. For a reduced positive rational $v/b$
use $u_j(v/b)=u_j(v)\ov{\omega_j(b)}$ and set $u_j$
to zero at nonpositive rationals. As in M take the local
weak limit of the measures
\[
      \sum_{n\ge1}\frac1n\,
        \delta_{(n/X,\ n,\ (u_j(n+\alpha))_{j,\alpha\in\Q})}
          \quad\text{on }(0,\infty)\times\bZ\times(\D^k)^\Q ,
\]
where the subscript $j$ runs from $1$ to $k$.
The base $(t,z)$ has law $\dd t/t$ times Haar.
Write $Y_\alpha$ for the vector at $\alpha$ and
$M_j$ for the conditional mean of $Y_{j,0}$ given
the base and the other vectors. Translations by one
preserve this law. Integer dilations act by
$(t,z)\mapsto(dt,dz)$ and
$Y_{j,\alpha}\mapsto(\lim_X\omega_j(d))Y_{j,\alpha/d}$,
with image law weighted by $K_d(z)$ by \eqref{eq:exact}.

Use the exterior measurability and recovery results
of V in the vector form \cite[Lemmas 3.1 and 3.2]{P}.
First, each $M_j$ is measurable from the base and the
vectors outside any prescribed finite set. Second, on
a sequence $R\to\infty$ there are disk-valued observations
$O_j$ with length $R$ words in deterministic lists of
log cardinality $o(R/\log R)$ in the limiting law.
With the same notation for integer realizations,
M, (4.2), gives
\begin{equation}\label{eq:recover}
          \E_r\sum_{X/16\le n\le5X}
            \frac{|O_j(rn)-\omega_j(r)M_j(n)|^2}{n}=o(1).
\end{equation}
For the integer realizations one first takes $X\to\infty$
at fixed $R$. Approximate the observations in local
$L^2$ by continuous cylinder functions with values in
the disk, and let the accuracy improve sufficiently
slowly for all fixed readings at $dn+v$. Indeed dilation
costs at most $d$ in squared error in the limit, and
one uses only countably many fixed readings. For the
finite lists the mean distance to a nearest word on
aligned blocks tends to zero at fixed $R$ by testing
the continuous distance function with a residue condition.
This is the realization in M, Section 4. We can take
$R$ increasing as slowly as needed for \eqref{eq:budget}
and $R\le(\log((\log y)/1000))^{1/100}$.

Use $t_0=k d_s+s+10$. By M, (4.6) and (4.7), on a
subsequence there are disk-valued tests $G_j$ indexed
also by a precision $a_1=1,2,\ldots$, supported on $I_0$
and single words on each aligned $R$-block there, with
fixed lists for each $a_1$. Write $\epsilon_1=\epsilon_1(a_1)
\to0$. Then
\begin{align}
    \E_E\|O_j-G_j\|_{U^{t_0}(E)}
                               &\le\epsilon_1+o(1),            \label{eq:firstnorm}\\
 \left|\ip{u_jW-G_j}{A\ind_{I_0}}_{\har}\right|
                               &\le D(\epsilon_1+o(1))         \label{eq:firstpair}
\end{align}
for the full aligned $R$-blocks $E$ of $I_0$ and any
test $A$ of cost $D$ at length $R$ on any fixed list.
The limiting bound is independent of the list, which
can depend on $a_1$. The two estimates come from a single
minimization of squared error against $O_j$ over lists
of increasing complexity, after replacing $u_jW$ by
$O_j$ in test pairings. In particular they do not require
a lower bound on any global correlation.

\subsection{Preservation of the cubes at this length}

We claim that for all sufficiently large $a_1$,
\begin{equation}\label{eq:g}
       \E_r\,\mathcal S\left(
           \psi(n)\prod_j G_j(r(n+\ell_j));\mathcal I\right)\gg1
\end{equation}
with a lower bound independent of $a_1$ for $X$ large
depending on $a_1$.

First replace $u_j$ by $M_j$ in \eqref{eq:signal}.
For each term of the telescoping difference consider
the $d_s$-th power of its norm on a sliding block of
fixed length $b$. For a cube on which all the sites at
all the vertices are distinct the limiting integral
over the starts is zero. Condition at a single occurrence
of $Y_{j,0}-M_j$ after translation. The exterior
measurability of the other means and the base measurability
of periodic weights justify this. The interval of starts
and conversion from harmonic weight to counting weight
are also base data. Other cubes have proportion
$O_{k,s}(1/b)$, by the distinct shifts and a nontrivial
affine equation on the increments. This bounds the
limiting average over all starts. Use \eqref{eq:paving}
on the disjoint blocks in $\mathcal I$, then let $b$
tend to infinity. The $\mathcal S$ of the difference
tends to zero. This is the fixed-cube argument of M,
Section 12, now applied before any choice of a varying
short interval in the law.

Next \eqref{eq:recover} gives \eqref{eq:g} with $O_j$
in place of $G_j$ by the vertex bound, Cauchy--Schwarz
and the fact that a constant phase does not affect a
norm. All the positions used are inside $I_0$, since
the original blocks are a fixed relative distance from
the ends. Extend both sets of observations by zero
outside $I_0$ for this argument.

If \eqref{eq:g} fails with a sufficiently small fixed
lower bound along increasing precisions, some telescoping
term with one $O_j-G_j$ and other factors among $O,G$
has $\mathcal S$ bounded below in mean over $r$. Apply
\eqref{eq:repave} and \eqref{eq:marked} with $D=R$,
$b=1$ and $p=r$, covering $[RX/3,7RX]$. The lower bound
has fixed size, so the relative length used in subdivision
is fixed. The records for the $O$ words in
\eqref{eq:primemark} are available by the list property.
The rounding errors on the integers are harmless since
for each fixed $R$ the mark is bounded by $(2R)^{s+1}$
and one takes $X\to\infty$ first. For the $G$ words
use the nets of Section~\ref{sec:grids} at each fixed
precision $a_1$.

Here is the counting detail for both the rounding errors
and \eqref{eq:firstnorm}. For each vertex the proportion
of cube parameters placing its position within $C R$
of a given aligned $R$-block is $O_C(R/w_0)$ on a large
block of length $w_0$. This follows by counting the
base variable at fixed increments. The possible translations
$\ell_j p$ and the variation over boxes of side comparable
to $R$ only change $C$. Only boundedly many disjoint large
blocks can contribute for each aligned $R$-block. After
the $1/Q$ averaging the total weight of each is
$O(1/X)$. This argument also counts small boxes meeting
the given block by enlargement and handles the two
partial blocks at the ends of $I_0$ with negligible cost.

Thus the second conclusion of Section~\ref{sec:transfer}
after removing the prime gives an upper bound
$O_z(\epsilon_1)+o(1)$ in addition to the sieve replacement
error. Take $z$ large for the fixed lower bound, then
$a_1$ large for this $z$, and finally $X$ large for all
these choices. This contradicts the lower bound and proves
\eqref{eq:g}.

%% file: lifting.tex
\section{Two descents of the same test}\label{sec:lifting}

We now use the changes of scale from M, Sections 6--9.
We keep the last index random, since the useful laws
of divisors will only be specified after analyzing the
resulting tests. We give the details of this quantifier
and of the error bound that permits a single slowly
improving choice of precision.

\subsection{The lifts used here}

At a site $j$ put
$\cU_d C(n)=\ov{\omega_j(d)}C(dn)$. For a band
$[2^b,2^{b+\eta})$ let $U_b C$ be the average of
$\cU_p C$ on its primes with weights proportional to
$1/p$. For an initial length $K_0$ at $K_0 X$ the
level $a$ has length $2^a K_0$ at $2^a K_0 X$, with
length rounded down when necessary for descents. Radius
$r$ means support within $r$ in binary logarithms of the
indicated point. Write $F_a(A)=\ip{u_jW}A_{\har}$ on a
test at level $a$. We use this also with $u_j,W$ and
the phase all replaced by one.

Here are the inputs from M. By M, Lemma 7.2, one can
carry a test in the closed convex hull of waves chosen
on successive intervals of separation at least the
current length, to the corresponding class for the new
length. More precisely the separation is between the
boundaries of the intervals, with a free further cut for
each wave. This class includes $G_j$ at length $R$.
A member is disk-valued with aligned cost at most two.
Any succession of descents of total band width at most
one has cost at most four at the starting length of the
lifts, also at each intermediate length. This last fact
is just the spacing of the partition read on a progression,
for each choice of the primes.

For good integral indices $b$ the lifts $V_b$ from
level zero and the descents satisfy M, (8.2),
\begin{equation}\label{eq:both}
        F_b(V_b A)= F_0(A)+O(1/a_2),\qquad
        F_0(U_b C)= F_b(C)+O(1/a_2),
\end{equation}
simultaneously on fixed lists and costs and radii at
most three. Here $a_2\to\infty$ is the parameter of
M, Proposition 8.1. The lift has norm at most the
original harmonic norm up to $O(1/a_2)$ by M,
Proposition 6.1. We use exactly the choices from M,
Section 9, with $K$ denoting its length $H$ just
before the final lift.

Put
\begin{equation}\label{eq:finalbands}
   T_*=(\log y)/1000,\qquad U=T_*/D_*^{10},\qquad
        T_*/D_*^8\le i\le T_*/D_*^7 ,
\end{equation}
where $D_*\to\infty$ sufficiently slowly that
$D_*=T_*^{o(1)}$ and \eqref{eq:budget} holds. Start
with $K_0=R$. Until $K_0\ge T_*^{100}$ take
$T=\min(K_0^{1/200},T_*^{1/1000})$ and a good index
$b$ in $[T^{0.55},T^{0.60}]$. Replace $K_0$ by
$2^b K_0$ and the test by its lift. Use
$a_2=(\log\log\log T)^\gamma$ for sufficiently small
fixed $\gamma>0$ at the fixed precision $a_1$, and
$\eta=a_2^{-50000}$. These are the first bands of M,
Section 9, with its auxiliary indices at
$\lceil T^{0.7}\rceil$ and in $[T^{0.85},T^{0.90}]$.
The hypotheses M, (6.1) and (8.1), follow from the
powers just given and \eqref{eq:scales}. Use common good
indices for the finitely many sites, the constant array
and the lists for products with conjugates.

The sum of $1/a_2$ over these earlier steps is $o(1)$,
since $\log T_{\rm next}\gg T^{0.55}$ until a cap is
reached and the capped step occurs at most once. Thus
the sum of the widths is also $o(1)$. Write $b_0$
for the product of independent draws from these bands
with the descent weights, so
\[
      T_*^{100}\le K\le\exp(T_*^{1/1000}),\qquad
                     b_0=(1+o(1))K/R.
\]
All primes used exceed $2R$ eventually and are at
most $y$. Two independent copies of $b_0$ share a
prime with probability $o(1)$. Indeed the successive
bands are disjoint and the maximal point masses are
$O(b/(\eta 2^b))$ by the prime number theorem on
these bands, summable to $o(1)$ by their growth.

For the last step take $T=T_*$, with $i$ drawn with
probabilities proportional to $1/i$ on the integers in
\eqref{eq:finalbands}. Take the auxiliary indices in M
at $\lceil T_*/D_*^5\rceil$ and in
$[T_*/D_*^3,T_*/D_*^2]$, with $a_2\to\infty$ sufficiently
slowly that $e^{a_2^{60000}}=o(\log D_*)$ and the previous
size restrictions hold. Again $\eta=a_2^{-50000}$.
For every good $i$ use the corresponding lifts $C_j$.
Set them to zero for the other indices, of probability
$o(1)$. We have $N=2^i,L=KN$ as in the proposition.
In constructing each lift restrict to the upper blocks
meeting the dilated support interval as in M, Section 9.
The total extension beyond the rescaled $I_0$ in either
logarithmic direction is $o(1)$, so the required support
holds. In particular, for good $i$,
\begin{align}
        \|C_j\|_{\har}&\le\|G_j\|_{\har}+o(1),\notag\\
        \ip{u_jW}{C_j}_{\har}
        &=\ip{u_jW}{G_j}_{\har}+o(1)
                =\|G_j\|_{\har}^2+O(\epsilon_1)+o(1) .        \label{eq:ends}
\end{align}
Here we used \eqref{eq:both} and \eqref{eq:firstpair}.

\subsection{Averaging over the final level}

Fix $0<\delta<1/20$ and let
$\delta'=\eta\lfloor\delta/\eta\rfloor$. Use cells
$[v,v+\delta')$ in binary logarithms with an arbitrary
common origin. Draw $d$ independently of $i,b_0$, with
$d\le e^U$, prime factors $>2R$, and $\Gram\le2$
for its law $\mu$. Given $i$ and the cell of $d$, draw
$p$ with weights proportional to $1/p$ from the primes
in
\begin{equation}\label{eq:lastprime}
                  [2^{i-v},2^{i-v+\delta'}).
\end{equation}
It is independent of $b_0,d$ given this information. Put
$D=b_0dp$. We have
\begin{equation}\label{eq:gdown}
   \E_{i,D}\|G_j-\cU_D C_j\|_{\har}^2
         \ll\epsilon_1+\delta+\sqrt{\Gram(\mu)-1}+o(1)
\end{equation}
with an absolute implied constant for fixed initial data.
The $o(1)$ is uniform in the law and grid origin at fixed
$\delta,a_1$. Neither the lifts nor the law of $i$
uses $\delta$ or $\mu$.

Here is the verification, retaining the average before
the final selection in M, (9.6)--(9.8). At the base
length $K$ before the last lift we need
\begin{equation}\label{eq:mod}
  \E_i\sup_C
   |\E_{d,p\mid i}F_0(\cU_d\cU_p C)-F_0(U_i C)|
                       \ll\sqrt{\Gram(\mu)-1}+o(1)
\end{equation}
for upper tests of fixed bounded cost and radius at most
$5/2$ and modulus at most one. Split the last band into
bands of width $\eta$ indexed by $v'=v-l\eta$,
$0\le l<\delta'/\eta$, so their lower endpoints are
$2^{i-v'}$. The law of $l$ is uniformly within $o(1)$
in total variation of the uniform law by the prime number
theorem and $|v|\ll U+1=o(i)$. Draw $b$ independently
and uniformly from $\eta\Z$ in $[B,2B]$ with
$B=T_*/D_*^9$. Thus $|v'|=o(B)$ and $B=o(i)$.

For fixed $d,l,b$, M, (8.6), gives
\begin{align*}
       F_0(\cU_d U_{i-v'} C)
          &= F_b(\cU_d U_{i-v'-b} C)+o(1)\\
          &= F_{b+v'}(K_d\,U_{i-v'-b} C)+o(1)
\end{align*}
outside $i$ of probability $o(1)$. The first comparison
uses the test $\cU_d C$ at $i-v'$ of bounded cost since
$d/2^{v'}=1+O(\delta)$. The two bands at $i-v',i-v'-b$
are disjoint and the exceptional bounds are uniform in
these translations of the lists, by the fixed-level
estimates of M, Section 8. The second equality before
errors is exact by \eqref{eq:exact} and $W(dn)=W(n)$.
On exceptional indices all the expressions are bounded
uniformly, using the middle expression to bound the last.
Thus we can average absolute errors, uniformly also in
the upper test.

The law of $b+v'$ differs by $o(1)$ in total variation
from the common uniform law on the grid with the given
origin and mesh $\eta$ in $[B,2B]$, since $\eta$
divides $\delta'$ and $|v'|/B=o(1)$. With this law
average $K_d$ at a fixed level $u=b+v'$. Deleting
$\E_d K_d$ costs $O(\sqrt{\Gram(\mu)-1})+o(1)$ by
Cauchy--Schwarz in harmonic measure with weight $W$.
Indeed its centered squared norm there is the Haar
variance times the mass up to $o(1)$, by counting
multiples with moduli at most $2R e^{2U}=X^{o(1)}$
and the coprimality with the old primes. The other
factor is bounded by the mass bound because the test
is disk-valued. Finally M, (8.6), compares
$F_u(U_{i-u}C)$ with $F_0(U_i C)$, with the same
exceptional-set argument. This proves \eqref{eq:mod},
including for the constant array with trivial phase
and no weight.

Expand the square in \eqref{eq:gdown}. For the cross
term replace $G_j$ by $u_jW$ in its pairing with
$\E_{D\mid i}\cU_D C_j$ using \eqref{eq:firstpair}.
The cost in the error is $O(\epsilon_1+\delta)+o(1)$,
since $1\le dp/N<2^{2\delta'}$ and the support outside
$I_0$ has harmonic mass $O(\delta)+o(1)$, also with
$W$. The test cost on initial blocks is at most four
by spacing. Use \eqref{eq:both} at the earlier descents,
then \eqref{eq:mod} and \eqref{eq:both} at the last one.
All intermediate costs are bounded by spacing and the
supports have extra radius at most $2\delta+o(1)$.
The resulting cross term is $\ip{u_j W}{C_j}_{\har}$
in mean up to the stated errors. For
$\E_D\|\cU_D C_j\|_{\har}^2$ apply the same descents
to $|C_j|^2$ with constant array and trivial phase.
The resulting term is $\|C_j\|_{\har}^2$, in mean with
error $O(\sqrt{\Gram-1})+o(1)$. Now \eqref{eq:ends}
proves \eqref{eq:gdown}.

%% file: comparison.tex
\section{Freeing the spacing and the base}\label{sec:comparison}

The two conclusions concerning the tests will come from
\eqref{eq:gdown} in different ways. We first use $d=1$
to transport the lower bound. We then compare the two
readings at $d,d'$ by coupling their last primes. In
particular we will have no need for a mean square
approximation of $u_j$ by $G_j$.

\subsection{Transport of the original cubes}

Take $d=1$, grid origin zero and a small fixed
$\delta=\delta_0>0$. At each fixed $D$ one can insert
$W$ into the squared norm on the left of
\eqref{eq:gdown} with uniform error $o(1)$, since the
integrand has bounded cost on length $R$ at fixed
precision. Indeed freeze the harmonic weight on
$R$-blocks and apply \eqref{eq:primemark} in one
variable on a covering interval with primes $r$.
Their law is uniform and $R$ a power of two.
Substitute the marked variable $r(n+\ell_j)$.
Harmonic weight on $n+\ell_j$ dominates $1/X$ up to
a constant on $J_X$. We obtain
\[
 \E_{i,D,r}\frac1X\sum_{n\in J_X}
       |G_j(r(n+\ell_j))-\ov{\omega_j(D)}
                     C_j(rD(n+\ell_j))|^2
                       \ll \epsilon_1+\delta_0+o(1).
\]
The prime $r$ is drawn independently. By telescoping
and the vertex bound, \eqref{eq:g} gives
\begin{equation}\label{eq:liftedsig}
     \E_{i,b,p}\mathcal S\left(
                \psi(n)\prod_j C_j(bp(n+\ell_j));\mathcal I
                         \right)\gg1,\qquad b=r b_0 ,
\end{equation}
first taking $\delta_0$ small and then $a_1$ sufficiently
large. The total error in the lower bound is
$O(\sqrt{\epsilon_1+\delta_0})+o(1)$.
Here $b/K\in[1-o(1),2+o(1)]$ on its support, and $p$
is independent of $b$ given $i$, with weights proportional
to $1/p$ on $[N,2^{\delta_0'}N)$. Independent copies
of $b$ share a prime with probability $o(1)$ by the
estimate for $b_0$ and the bound $O((\log R)/R)$ for
the first prime. All these primes are eventually
coprime to $M$.

Apply \eqref{eq:repave} with scale $L$ and $d=bp$,
using the blocks of \eqref{eq:direction}. The range
$[Z/3,7Z]$ suffices by the bounds on $bp/L$.
In \eqref{eq:marked} the arrays are $D_j(v)=C_j(bv)$.
Their costs at length $N$ are bounded by restriction.
Use Section~\ref{sec:transfer} with $P=N$ and
$J'=[N,\sqrt 2 N)$, and the first conclusion there.
In the resulting unweighted sum the new integer spacing
$a'$ in $J'$ satisfies $ba'\le4L$. Enlarge the sum to
all $1\le ba'\le4L$ by nonnegativity at fixed $a'$.

Now multiply $m,\mathbf v,a'$ by $b$, writing $a=ba'$
and reusing $m,\mathbf v$ for the scaled position and
steps. With $m_\nu=m+\nu\cdot\mathbf v$ the expression
known to be bounded below becomes
\begin{equation}\label{eq:bgrid}
 \E_{i,b}\frac1Q\sum_{I,r'}\frac1{L w^{s+1}}
 \sum_{\substack{m_\nu\in I\ (\text{all }\nu)\\1\le a\le4L}}
 b^{s+2}\ind_{b\mid m,\mathbf v,a}
   \prod_\nu\conj^{|\nu|}
       \left(\ind_{m_\nu\equiv r'\bmod M}B_i(m_\nu,a)\right),
\end{equation}
where $r'$ runs through all classes. In passing to this
normalization we used $bN\asymp L$, $|I_b|\asymp w/b$
and nonnegativity before opening each cube.

Without the mark the test is independent of $b$ given
$i$. Tile the position and step variables at length $L$.
On each such box, with $a$ ranging over $[1,4L]$, all
the arguments of each $C_j$ cross only boundedly many
aligned blocks. We may thus apply Lemma~\ref{lem:grid}
in dimension $s+2$ since $b=L^{o(1)}$. To justify the
cuts along $m_\nu+\ell_j a$ or $m_\nu$, subdivide at
a fixed fine relative precision $\gamma$. Boundary
strips at any such cut have mass $O(\gamma+b/L)$ with
or without the mark, by the coefficient one on $m$.
Alternatively use this same estimate for each wave in
a cost-bounded combination. On the remaining boxes
integer affine substitution gives words of bounded
complexity. Only $O((w/L)^{s+1})$ boxes of side $L$
are needed per $I$, so their normalized errors sum to
$o(1)$ after letting $\gamma$ decrease. This removes
the entire mark in \eqref{eq:bgrid} and gives
\eqref{eq:direction}. The identical calculation in
two variables gives part 3 of Proposition~\ref{prop:transfer}
at fixed precision, uniformly by the last observation
after Lemma~\ref{lem:grid}.

\subsection{Comparison on the full integer variable}

For fixed $\delta$ take $d,d'$ in a common cell
$[v,v+\delta')$ in binary logarithms. Suppose both
marginals have $\Gram\le2$ and the support required in
the proposition. Couple the readings in \eqref{eq:gdown}
using the same $b_0$ and the same prime $p$ from
\eqref{eq:lastprime}. Write
\[
          E(n)=|\ov{\omega_j(d)} C_j(dn)
                   -\ov{\omega_j(d')} C_j(d'n)|^2 .
\]
Eliminating $G_j$ and the common phase gives
\begin{equation}\label{eq:tworeadings}
       \E_{i,d,d',b_0,p}\sum_{u\ge1}\frac{E(b_0pu)}{u}
       \ll\epsilon_1+\delta+
               \max_\mu\sqrt{\Gram(\mu)-1}+o(1)
\end{equation}
with the maximum over the two marginals.
Here it matters that the denominator is $u$.

Fix $i,d,d'$ and put $S=2^v$, $P=N/S$. At fixed
$b_0$ the average over $p$ in \eqref{eq:tworeadings} is
\[
               \sum_n\frac{E(b_0 n)}n \E_p K_p(n).
\]
Its support is at scale $XRP$. The integrand $E(b_0 n)$
has bounded cost on blocks of length comparable to
$L/(S b_0)\asymp RP$ by restriction. Since $R=P^{o(1)}$
and $P\le(\log X)^{1/4}$, apply \eqref{eq:primemark}
on power-of-two blocks of this size, freezing $1/n$.
The probabilities have size $O_\delta((\log P)/P)$
and the estimate is uniform over all the cells in use.
This removes the prime mark with error $o(1)$. The
remaining expression in the $b_0$ average is
\[
                   \E_{b_0}\sum_n K_{b_0}(n) E(n)/n .
\]
Now use blocks of length comparable to $L/S$. The test
$E$ has bounded cost and is independent of $b_0$, with
$b_0=(L/S)^{o(1)}$. Lemma~\ref{lem:grid} applies in
one dimension by the earlier collision bound. Again
the harmonic weight may be frozen on the blocks. Thus
the left side of \eqref{eq:tworeadings} equals
$\E_{i,d,d'}\sum_n E(n)/n+o(1)$.

\subsection{One choice of precision}

For each $a_1$ all the errors in these calculations
apart from the explicit terms in \eqref{eq:tworeadings} tend to
zero uniformly under the indicated support and collision
bounds. For part 3 of the proposition, the deterministic
bounds are $U/\log L=o(1)$, $1/R$ and the lower bound
$2R$ on prime factors. The earlier products $b_0,b$
have their own uniform bounds at each precision. For
the test multiplying $B_i$ in part 3 impose successive
integer bounds on complexity and side constants. Impose
also the first $a_1$ widths in a decreasing sequence
and the fixed width $\delta_0$. A sufficiently slow
diagonal increase of $a_1$ now proves part 1, part 3
and the fixed-width version of part 2, with the same
tests. In particular we have required no rate for
$\Gram-1\to0$ for any future pair.

For \eqref{eq:admissible} and a fixed width we may
choose the grid origin so that separation into different
cells has probability $o(1)$, by averaging the origin
and using convergence in probability of the log difference.
Conditioning on the common-cell event preserves
$\Gram-1=o(1)$ by positivity of the kernel $\gcd-1$.
The omitted pairs cost $o(1)$ in \eqref{eq:comp}, since
each dilated array has uniformly bounded harmonic norm
by support and the pointwise bound. Let the fixed width
tend to zero to finish Proposition~\ref{prop:transfer}.

%% file: models.tex
\section{Models on the full rectangle}\label{sec:models}

Retain the distribution of $i$ in Proposition~\ref{prop:transfer}.
At each level use the domain
\[
        \Omega_i=\big([Z/4,8Z]\times[1,4L]\big)\cap\Z^2,
                     \qquad u=Xa/m=(a/L)/(m/Z).
\]
For functions on these domains put
\begin{equation}\label{eq:inner}
     \ip{A}{B}=\E_i\frac1{ZL}\sum_{\Omega_i}
                         A_i(m,a)\ov{B_i(m,a)} ,
                     \qquad \|A\|_2^2=\ip A A .
\end{equation}
The mass is bounded and bounded below. The test at an
individual level can use the data at that level.

\subsection{The class and its residuals}

A model is a function of the form
\begin{equation}\label{eq:model}
  c_i\,\ind_{J_i}(m/Z)\ind_{K_i}(a/L)\,
             \psi_i(m,a)(m/Z)^{\mathrm{i}t_i}F_i(g_i(u)\Gamma) ,
\end{equation}
where $J_i,K_i$ are intervals, the scalars $c_i$ and
periodic functions $\psi_i$ are bounded, and the periods
are bounded. The last factor has bounded complexity as
in Section~\ref{sec:grids}, using real polynomial maps in
exponential coordinates. Both $|t_i|$ and the absolute
values of the coefficients of $\log g_i$ are at most
$Q^D$ for some fixed $D$. All bounds are uniform but can
be different for different models. We can also set
$c_i=0$ on any set of levels. The class contains constants
and is closed under products and conjugation. Call $t_i$
the height of the indicated representation. At height
zero the last factor can still oscillate rapidly.

A bounded array $\Pi$ is called approximable if at any
accuracy $\alpha>0$ a fixed finite sum of models $\Pi^*$
satisfies $\limsup\|\Pi-\Pi^*\|_2\le\alpha$. The terms
may depend on $\alpha$. We will use
\begin{equation}\label{eq:res}
                  R_i=B_i-\Pi_i
\end{equation}
with $\Pi$ approximable. We call $R_i$ a residual, using
the subscript or the whole array $R_\bullet$ to distinguish
it from the first length $R$. For each real $\tau$ write
$M_\tau(m)=(m/Z)^{\mathrm{i}\tau}$ at level $i$.
The number $\tau$ may vary with $X$ but will be
\emph{the same at every level}.

We need to rule out the following type of local correlation
for a suitable residual. Fix $Y=Q^A$ for a constant
$A\ge1$ and let $W_i(u)$ have the form of the last
factor in \eqref{eq:model}. On a set of $i$ of probability
bounded below suppose there are $\gg Y$ rectangles
$I_x\times J_x\subset\Omega_i$ with $I_x$ disjoint,
$|I_x|\asymp Z/Y$, $|J_x|\asymp L$ and
\begin{equation}\label{eq:family}
  \left|\sum_{m\in I_x,\ a\in J_x}
     R_i(m,a) W_i(u)\psi_x(m,a)
                    F_x(g_x(m,a)\Gamma)\right|\gg ZL/Y .
\end{equation}
Here each $\psi_x$ is a bounded function of bounded
periods and the words have bounded complexity, with
\emph{no} restriction on the sizes of the coefficients
of the polynomial maps $g_x$. The index $x$ is local
to the level. Only $W_i$ is common to the rectangles.
By finite selections one may use a common space and
separate classes for the periodic conditions.

\begin{prop}\label{prop:nolocal}
Assume GRH. On a subsequence one can take
\begin{equation}\label{eq:single}
           \Pi=M_\tau\Pi_0,\qquad |\Pi_0|\le1,\qquad
                   |\tau|\le Q^{D_*}
\end{equation}
for some fixed $D_*$, with $\Pi_0$ approximable by
sums of height-zero models, such that \eqref{eq:family}
is impossible for $R_\bullet=B-\Pi$, including on
subsequences. Either $\Pi_0=0$ or for every admissible
pair, independently of the level draw,
\begin{equation}\label{eq:centertest}
      \E_{d,d'}|\omega(d)d^{-\mathrm{i}\tau}
                         -\omega(d')(d')^{-\mathrm{i}\tau}|^2=o(1)
\end{equation}
on every further subsequence.
\end{prop}

Sections~\ref{sec:pairs}--\ref{sec:descent} reduce
\eqref{eq:family} to the case of a point as the local
space, at a possibly larger fixed $A$. Sections
\ref{sec:frequencies} and~\ref{sec:concentrated} exclude
that case. First we give the reason for using two-variable
polynomial tests in this proposition.

\subsection{Changing the norm at one vertex}

For intervals $I,J$ of lengths $w,l$ respectively,
$1\le l\le w$, use the joint norm $U^t(I\times J)$
defined by counting cubes of pairs divided by their
number. Suppose $V$ is disk-valued on this box.
Use further factors bounded by one, each read at a form
\begin{equation}\label{eq:away}
             m+\nu\cdot\mathbf h+c a,\qquad
       0\ne\nu\in\{0,1\}^s,\quad c\in\Z\text{ fixed}.
\end{equation}
Denote their product by $D(m,\mathbf h,a)$ and include
in it the indicators of $m+\nu\cdot\mathbf h\in I$
for all $\nu\ne0$. With $t$ the number of factors, adjoining an extra
factor equal to one of type \eqref{eq:away} if the
count is less than two, we claim
\begin{equation}\label{eq:mixed}
 \left|\frac1{w^{s+1}l}
       \sum_{m,\mathbf h,a} V(m,a)D(m,\mathbf h,a)\right|
                                  \ll \|V\|_{U^t(I\times J)}
\end{equation}
by zero extension of $V$. The constant is independent
of $w/l$.

Translate both intervals to start at zero and adjust
the functions on the forms. Use a cyclic group of size
$P\asymp w$ with sufficiently large fixed comparison
constant for $m,\mathbf h$. Extend the functions from
the necessary ranges in this group by zero. The indicators
at the neighbors force representatives of the increments
of modulus less than $w$, so no other sum wraps around
the group on the support. Keep $a$ on $\Z$ with counting
measure divided by $l$, and use probability on the
cyclic variables. This costs a fixed factor.

To remove \eqref{eq:away}, take $j$ with $\nu_j=1$.
The translation
\[
        (m,a,\mathbf h)\longmapsto
           (m+b,a+d,\mathbf h-(b+cd)\mathbf e_j)
\]
fixes the factor and translates the distinguished input
by $(b,d)$. Average inside the sum with $b$ uniform on
the group and $d$ uniform on $[l]$, independently.
Use Cauchy--Schwarz on the outside and discard the
invariant factor. At each use $a$ can be restricted
to an interval of length $O_t(l)$ by the translated
copies of $V$. Extend to all $a$ after squaring the
inner modulus, before expanding. The cost of Cauchy--Schwarz
is therefore bounded. On expanding, the other factors
now have two copies, one conjugated, with independent
translations. Repeat, taking all previous choices among
the outside variables. Each new translation fixes all
earlier translates of the factor being removed.

At the end the $\mathbf h$ variables disappear. After
a change of base by the sum of the first translations
in each pair, we have, under a $2^t$-th root, the cube
average of $V$ with steps uniform in the first coordinate
and distributed as a difference of two independent draws
from $[l]$ in the second. Now put the second coordinate
on a cyclic group of size $P'\asymp_t l$ with a sufficiently
large factor, again at bounded cost. Each difference
density relative to probability has nonnegative Fourier
coefficients, with sum $P'/l$ by autocorrelation.
Expand these densities. A character of a step is a
product of characters at its neighbor and the base.
The mixed cube inequality on the product group and
invariance of $U^t$ under modulation by characters for
$t\ge2$ prove \eqref{eq:mixed}. Supported cubes lift
by their two-dimensional face relations, so conversion
to the rectangle normalization costs only a fixed factor.

A lower bound for this joint norm gives a large correlation
with a word of bounded complexity in $(m,a)$. Indeed
encode the translated box by $m+10w a$ and extend by
zero to an interval of length $10wl$. All parallelogram
relations on the support lift exactly, since the first
coordinate has length $w$. Thus supported cubes correspond
and the total cube counts are comparable. Raise the order to at least four if needed by cyclic
zero extension and monotonicity on the encoding interval.
Apply the interval inverse theorem of Green, Tao and
Ziegler \cite[Theorem 1.3]{GTZ}, using the polynomial
form with connected simply connected group in
\cite[Theorem 1.2 and Definition 2.7]{LSS}. Normalize
the observable by a bounded factor to be disk-valued
and compose the polynomial map with the encoding form. This explains why
we can use an inverse theorem on an interval despite
the different side lengths.

%% file: pairs.tex
\section{Pairs of local tests}\label{sec:pairs}

We prove the reduction in Proposition~\ref{prop:nolocal}
for any approximable $\Pi$ in \eqref{eq:res}. Assume \eqref{eq:family}
and retain a set of levels of probability bounded below.
Our operation is to obtain a symmetric graph on the
intervals at each such level, after further selection.
The edges give correlations of pairs of local tests
without the common ratio factor. These correlations
come from either $B_i$ or a single term of an approximation
of $\Pi_i$. The correlations used at the vertices throughout
are still the original ones with $R_i$.

\subsection{Geometry of the graph}

Use $h$ a sufficiently large constant times $Z/Y$
that $|I_x|\le h/100$. Write $hx$ for the left endpoint.
After thinning by only a fixed factor the $x$ are
$1$-separated in a dyadic interval $[Y_0,2Y_0)$ with
$Y_0\asymp Y$. This uses disjointness and the lower bound
on the lengths. Write
\[
       A_x(m,a)=\ind_{I_x}(m)\ind_{J_x}(a)\,
                         \psi_x(m,a) F_x(g_x(m,a)\Gamma).
\]
We claim that, on a set of levels still of probability
bounded below, there is a prime scale
\begin{equation}\label{eq:pscale}
   (\log Q)^{B_0}\le P\le\min(Q^{1/40},e^{U/3})
\end{equation}
with $B_0$ any sufficiently large fixed constant, and
$\gg Y_0 N_P^2$ edges $(x,z,p,q)$, symmetric under
$(x,z,p,q)\mapsto(z,x,q,p)$. Here $N_P$ counts primes
in $[P,2P)$ and $p,q$ are such primes. On each edge
\begin{align}
             |p x-q z|&\le P/10,                                  \label{eq:location}\\
 \left|\sum_{v,b} A'_x(qv,qb)\ov{A'_z(pv,pb)}\right|
                                             &\gg h L/P^2 .         \label{eq:edge}
\end{align}
The notation $A'_x$ indicates that we allow additional
box or fixed-period restrictions on $A_x$ and a bounded
scalar. In particular there is an intersection with
lengths $\gg h/P,L/P$ respectively.

Align \eqref{eq:family} by constant phases and sum,
averaging in $i$ as in \eqref{eq:inner} with zero off
the selected levels. The total test is bounded since
the position intervals are disjoint. Approximate $\Pi$
in \eqref{eq:res} in that norm, at a fixed accuracy
small compared with the resulting lower bound. By
Cauchy--Schwarz the correlation persists, with one of
$B_i$ or one model term, on a positive proportion of
levels at fixed precision. In the latter case absorb
the scalar, box cuts and periodic conditions in $A'_x$.
After normalizing by fixed constants we therefore have
\begin{equation}\label{eq:edgeinput}
    \left|\frac1{ZL}\sum_{m,a} D_i(m,a)W'_i(u)
                    \sum_x A'_x(m,a)\right|\ge c>0,
\end{equation}
where $W'_i$ is a ratio factor as before and $D_i=B_i$
or $D_i=(m/Z)^{\mathrm{i}t_i}$ with $|t_i|\le Q^D$ for fixed $D$.

\subsection{Choosing the primes}

Take all full cells in \eqref{eq:pscale} in binary
logarithms of width $\delta'\to\delta$ supplied by
Proposition~\ref{prop:transfer}, using a small fixed
width still to be chosen. The reciprocal mass $V_*$ of
their primes tends to infinity by Mertens' theorem
and $U/\log\log Q\to\infty$. Choose a cell proportionally
to its mass and two primes independently within the cell
with weights proportional to $1/p$. Do this independently
of the level. The marginal $\Gram-1\le1/V_*$, and the
primes exceed $2R$. Part 2 of the proposition yields,
in mean over $i$ and cell, the bound $O(\delta)+o(1)$ for
\begin{equation}\label{eq:paircost}
      \E_{p,q}\sum_j\sum_{v\ge1}
       \frac{|\ov{\omega_j(p)}C_j(pv)-
                    \ov{\omega_j(q)}C_j(qv)|^2}{v} .
\end{equation}
For any fixed target precision, chosen in terms of
\eqref{eq:edgeinput} first, choose $\delta$ small enough.
Then on a positive proportion of the levels of
\eqref{eq:edgeinput} we may fix a cell at which this
precision holds. If $D_i$ is a pure power we do not
need the estimate. Write $P$ for the left endpoint
of the chosen prime cell in the original variable.
These conditional draws have probabilities
$O_\delta(1/N_P)$ for individual primes.

At such a level insert the mark
$\E_p p^2\ind_{p\mid m,a}$ in \eqref{eq:edgeinput}.
This costs $o(1)$. Indeed partition the $m$ variable
at length $L$. The change in $u$ at fixed $a$ is
$O(1/X)$ there. A ratio factor has variation
$O(Q^{O(1)}/X)=o(1)$ on such a block, by the polynomial
group law in the right-invariant metric and the Lipschitz
bound. The power if present has the same estimate.
Freeze these factors in $m$. What remains of the common
ratio factor is a word in $a$ with unrestricted coefficients.
Use part 3 of Proposition~\ref{prop:transfer} for $B_i$
and Lemma~\ref{lem:grid} alone in the pure power case,
keeping the local words in both variables. The collision
probability is $O_\delta(1/N_P)\le1/R$ for large $X$.
There are $O(Z/L+Y)$ pieces and the normalizations sum
to $O(1)$.

\subsection{Comparison after division}

Put $m=pv$, $a=pb$. If $D_i=B_i$ replace $B_i(pv,pb)$
by
\[
       \omega(p) \prod_j C_j^-(v+\ell_j b),\qquad
              C_j^-(n)=\E_q\ov{\omega_j(q)}C_j(qn).
\]
The cost is bounded by a constant times the square root
of \eqref{eq:paircost}. Indeed telescope, use Jensen
and Cauchy--Schwarz and for every $b\ll L/P$ use
$v+\ell_j b\asymp Z/P$ on the support. Thus the inner
mean squares are controlled by the harmonic sums there.
The factor $p^2/P^2$ is at most four. These bounds
are independent of $\delta$, which justifies the order
of the choices. For the pure power case extract $p^{\mathrm{i}t_i}$
exactly. The ratio $u$ is unchanged in both cases.

Write $A'=\sum_x A'_x$. The common remaining factor
is bounded on a box of size $O(ZL/P^2)$. Cauchy--Schwarz
in $v,b$ thus gives, for some $|\gamma_p|=1$,
\[
          \sum_{v,b}\left|\E_p (p^2/P^2)\gamma_p
                                      A'(pv,pb)\right|^2
                                                   \gg ZL/P^2 .
\]
For a given $p,q$ there are only $O(Y_0)$ overlapping
pairs of scaled position intervals by separation.
Each pair contributes $O(hL/P^2)$ before prime weights.
Expand the square and take absolute values of the sums
on these intersections. The bounds on the probabilities
give $\gg Y_0 N_P^2$ edges satisfying \eqref{eq:edge}.
They can be taken symmetric. If $qv\in I_x$ and
$pv\in I_z$, the lengths at most $h/100$ imply
\eqref{eq:location}. This proves the claim. It can
be applied anew at any stage of the induction, with
new constants and new tests for the same residual.

%% file: horizontal.tex
\section{What the comparisons imply on the abelianization}\label{sec:horizontal}

We induct in \eqref{eq:family} on the nilpotency step
and then on the dimension of the \emph{local} space.
The common factor $W_i$ is outside the induction.
We will either lower the dimension without increasing
the step, or obtain comparisons for all the horizontal
coordinates needed for a decrease of step. The argument
for the latter alternative follows V, pp.~94--97, where
there is just one polynomial variable. We describe the
two-variable argument, including the dependence on the
shorter side.

\subsection{Horizontal approximations}

On a real rectangle of side lengths $h_1,h_2$ a
\emph{bounded polynomial} will have bounded degree and
bounded supremum there. By interpolation all its
derivatives in the rescaled coordinates are bounded,
and it stays bounded on any fixed enlargement. A rational
polynomial here has bounded degree and a bounded common
denominator, with unrestricted numerators. We use the
same conventions for coordinate vectors.

If a polynomial orbit on an integer rectangle with both
sides tending to infinity has a Lipschitz test of zero
Haar integral with mean bounded away from zero in modulus
at bounded complexity, there is a nonzero rational
horizontal form $\xi$ of bounded size such that
\begin{equation}\label{eq:horiz}
             \xi(\log g)=R+S
\end{equation}
on the rectangle, with $R$ rational and $S$ bounded
polynomial in the conventions above. Here $\xi$ factors
through the abelianization of the Lie algebra. Indeed
use the corrected multiparameter theorem
\cite[Theorem 8.6]{GT}, \cite[theorem on p.~3 and
Section 4]{GTerr}. Choose the equidistribution tolerance small in terms of
the mean lower bound, the Lipschitz bound and the
rational data. At this fixed tolerance the exceptional
alternative in the erratum would bound one side by a
fixed constant. Both sides tend to infinity, even though
their ratio need not stay bounded. In coordinates translated to a corner,
the binomial coefficient of bidegree $(j,l)\ne(0,0)$
for the horizontal character is within
$O(h_1^{-j}h_2^{-l})$ of an integer. Expand in ordinary
monomials and round the free constant. Translating back
by an arbitrary integer vector preserves the denominators
and gives the required supremum bound in the original
box. A fixed progression in each variable is allowed by
inverting its substitution. The estimate for $S$ extends
from a subrectangle of comparable dimensions by interpolation.

At an individual vertex such a relation reduces dimension.
After finite selection fix $\xi$ and a rational vector
$U$ with $\xi(U)=1$. Write
\[
             g=\exp(SU)g_0\exp(RU),\qquad
                   g_0\in\exp(\ker\xi).
\]
The right factor gives a periodic coset of bounded period.
More generally a group polynomial with rational coordinate
polynomials of bounded denominator has this property.
In adapted Mal'cev coordinates the group difference
between values before and after translation by a sufficiently
divisible integer in either argument has integral coordinates,
by the polynomial group law with rational coefficients.
Representatives modulo the lattice can be taken in a
finite set by reducing rational coordinates of bounded
denominator to a bounded fundamental set. On a class
with representative $y$ the middle factor thus uses the
lattice induced by $y\Gamma y^{-1}$. This is a lattice
in the connected rational kernel by rationality and
commensurability. Freeze the left factor to fixed
accuracy on a fixed subdivision by the derivative bounds.
The resulting observables have bounded Lipschitz norms
on the new spaces, since left translation ranges over
a compact set. One class and subrectangle per vertex
retains a lower bound in \eqref{eq:family}, with new
fixed constants. Only a positive proportion of the
vertices at a positive proportion of levels is needed.

\subsection{Compared polynomials}

For an abelian space, truncate the Fourier expansion of
each local observable by Fej\'er averaging at fixed
accuracy before applying Section~\ref{sec:pairs}.
Retain one mode at each vertex and then a common mode
by selection. The constant mode already gives a point
as local space. Otherwise we have scalar tests $e(P_x)$.
Apply \eqref{eq:horiz} on the circle to their difference
in \eqref{eq:edge} after separating residue classes.
The nonzero integer character can be divided out.
We get
\begin{equation}\label{eq:hcomp}
        P_x(qv,qb)-P_z(pv,pb)=R_e(v,b)+S_e(v,b)
\end{equation}
on
\begin{equation}\label{eq:ebox}
                 |v-hx/q|\le h/P,\qquad |b|\le 5L/P .
\end{equation}
Indeed the intersection from \eqref{eq:edge} has
comparable dimensions, and \eqref{eq:location} gives
$|hx/q-hz/p|\ll h/P$.

For a nonabelian space, first take a Fej\'er expansion
in the central torus of $G/\Gamma$ and select a common
vertical character at the vertices, before forming
the edges. This uses the uniform Lipschitz bound under
central translation. Each retained component is still
bounded and Lipschitz. If the connected kernel of the
character has positive dimension the local test descends
to the smaller quotient and we use induction. Thus we
can take the center to be one-dimensional and the
character nonzero.

Let $\pi$ denote projection in the Lie algebra onto
the abelianization in a rational basis. We claim that
unless dimension can already be reduced, we can achieve
\eqref{eq:hcomp} for the vector
$P_x=\pi(\log g_x)$, up to a fixed rational automorphism
applied on one side of a bipartition. We retain
$\gg Y_0 N_P^2$ symmetric edges. We detail how to
exclude the horizontal relations which would prevent
this conclusion.

\subsection{Primes giving a relation at one vertex}

If \eqref{eq:horiz} on $|m-hx|\le C h$, $|a|\le C L$
occurs with fixed bounds at a positive proportion of
vertices on a positive proportion of levels, use the
dimension reduction above. Otherwise such vertices can
be deleted at negligible cost for any preassigned bounds.
In fact each vertex has at most $O(N_P^2)$ incident
edges by \eqref{eq:location} and separation. Negligible
here can be taken in mean over the levels, after which
we may discard levels and retain the same type of lower
bound.

We may also exclude \eqref{eq:horiz} on the dilated
orbit $g_x(qv,qb)$ on \eqref{eq:ebox} for all except
boundedly many labels $q$ at each remaining vertex.
To see this, fix a form and a denominator and suppose
there are two distinct primes giving the relation.
Use coordinates centered at an integer corner in the
original variables, and similarly on each dilated box.
The two substitutions into the original box have the
form
\[
          (v,b)\longmapsto (v_q+qv,b_q+qb),\qquad
                            v_q=O(h),\quad b_q=O(L).
\]
At top total degree $j+l>0$ the coefficient of $m^j a^l$
of the original horizontal polynomial has two approximations
of errors $O(h^{-j}L^{-l})$, with denominators dividing
$D q^{j+l}$ for the respective $q$ and fixed $D$.
Here coefficients refer to the translated variables.
They coincide since $P=L^{o(1)}$ and $h\gg L$, so the
denominator divides $D$. As in Lemma~\ref{lem:grid},
subtract this homogeneous part and descend in degree.
In the new variables the errors from the subtraction
at bidegree $(j',l')$ are
$O((P/h)^{j'}(P/L)^{l'})$ by the offset bounds.
This gives \eqref{eq:horiz} at the original vertex,
which was excluded. The exceptional labels cost
$O(Y_0 N_P)$ edges because after fixing a vertex and
both labels the other vertex has boundedly many choices.

\subsection{A subgroup with both projections onto}

On an edge write the pair polynomial as
\begin{equation}\label{eq:groupedge}
           (g_x(qv,qb),g_z(pv,pb))=U\,g_0\,V ,
\end{equation}
where $U$ has bounded polynomial coordinates on
\eqref{eq:ebox}, $V$ has rational polynomial coordinates,
and $g_0$ takes values in a connected rational subgroup
$K\le G^2$. Start with $K=G^2$ and trivial outer
factors. If either projection of $K$ is proper, a nonzero
rational horizontal form annihilates it. Indeed a
subalgebra of a nilpotent Lie algebra surjecting on
the abelianization equals the whole algebra, by taking
successive brackets modulo the lower central series.
Applying the form to \eqref{eq:groupedge} gives the
excluded relation for the corresponding prime.

When both projections are onto, a nontrivial kernel of
one gives a nonzero ideal in the other Lie algebra.
Taking the last nonzero iterated bracket of the ideal
with that algebra gives a central direction. Thus $K$
contains a full one-sided center. Split the edge into
classes for the periods including that of $V\Gamma^2$,
and freeze $U$ on a fixed subdivision. One rectangle
and class retains a sum of modulus $\gg hL/P^2$.
At a representative $y$ of the right factor the observable
on $K/(K\cap y\Gamma^2 y^{-1})$ has Haar mean zero,
since a one-sided central translation multiplies it
by the nontrivial vertical character or its conjugate.
Use \eqref{eq:horiz} in $K$, undo the progression and
extend the bound to \eqref{eq:ebox}. The earlier removal
of a horizontal coordinate gives a factorization of
$g_0$ with middle group of smaller dimension. Accumulate
the new outer factors in order on their respective sides
in \eqref{eq:groupedge}. The boundedness and rationality
claims persist by the group law.

At each such step we use the original large sum on the
edge with the new exact factorization. There are at most
$2\dim G$ reductions. Thus all the bounds needed for
the excluded relations on dilated vertices are fixed in
terms of the initial edge lower bound and complexity,
with finitely many rational data after each reduction.
These determine the bounds needed on the original vertices
by the two-prime calculation. The initial graph and its
lower bounds are obtained before the exclusions, so this
choice has no circular dependence.

We end with the graph of a rational automorphism
$\varphi$ from the second group to the first. Projecting
\eqref{eq:groupedge} to the abelianizations gives
\eqref{eq:hcomp} with $\varphi$ applied on the second
side. Retain one automorphism and denominator on a set
of edges of positive density. Loops cost $O(Y_0 N_P)$,
since \eqref{eq:location} forces equal labels on a loop.
Take a random bipartition and retain edges from the
first side to the second, keeping a fixed fraction.
Apply the automorphism to the horizontal polynomials
on the second side and symmetrize by reversal, using
interpolation between the two boxes \eqref{eq:ebox}.
This proves the claim. After any further selection
retaining positive vertex density we may restrict to
one side and undo its change of basis.

%% file: descent.tex
\section{A logarithm and a polynomial in the ratio}\label{sec:descent}

The polynomial comparison now has a special feature.
Taking coefficients in the spacing variable changes
the power of each prime in the next comparison. At
positive powers of the spacing variable the terms we
recover are exactly invariant under dilations. At
degree zero the logarithm is invariant up to addition
of a constant. We give a common calculation.

\subsection{Descending the coefficients}

Let $D$ bound the degree of the horizontal polynomials
in $m$. On a set retaining $\gg Y_0 N_P^2$ prescribed
edges of \eqref{eq:hcomp} we claim
\begin{equation}\label{eq:synch}
      P_x(m,a)=R_x(m,a)+T\log(m/(hx))+V(Xa/m)+E_x(m,a)
\end{equation}
where $R_x$ is rational in the convention of
Section~\ref{sec:horizontal}, $V$ is a polynomial of
bounded degree with no constant term, and $T$ and all
coefficients of $V$ have size $O(Y^{D+1})$. They are
common to the retained vertices of this level. The error
is bounded on $|m-hx|\le C h$, $|a|\le C L$ for each
fixed $C$. It need not be polynomial. We can prove this
one coordinate at a time since each step retains a fixed
positive density of the prescribed edges.

Write $P_x=\sum_l a^l P_{x,l}(m)$ in one coordinate.
Interpolating in $b$ in \eqref{eq:hcomp} gives
\begin{equation}\label{eq:column}
    q^l P_{x,l}(qv)-p^l P_{z,l}(pv)
             =R_{e,l}(v)+O((P/L)^l),\quad |v-hx/q|\le h/P ,
\end{equation}
where $R_{e,l}$ is rational. Suppose the current degree
in $m$ of this column is at most $j$, with $j+l>0$.
The rational term also has degree at most $j$ eventually.
Indeed at higher degrees, starting from the highest,
interpolation bounds its leading coefficient by a quantity
tending to zero, so it vanishes by the denominator bound.
For $\alpha_x=[m^j]P_{x,l}$, comparing top coefficients
and clearing denominators gives a bounded integer $b_*$,
positive and common, such that
\[
       \|b_*(q^{j+l}\alpha_x-p^{j+l}\alpha_z)\|_{\R/\Z}
                         \ll(P/h)^j(P/L)^l .
\]

Apply V, Theorem A.13, a prime-power version for
prescribed edges of the configuration argument of
\cite[Theorem A.6]{Pilatte}. Use $Y_0,P$ for its
location and prime parameters, degree $j+l$, a sufficiently
small fixed density and
$H_0=c(h/P)^j(L/P)^l$ with $c$ small and fixed. By
\eqref{eq:pscale} we have the required lower bound by
a power of $\log Y_0$ for $P$ on choosing $B_0$ large,
and $P\le Y_0^{1/3}$. Also $H_0\ge P^{3(j+l)}$ since
$P=L^{o(1)}$ and $h\gg L$. The theorem allows $H_0$
to be arbitrarily large above this lower bound. After
dividing by $b_*$ and absorbing integers we get
\begin{equation}\label{eq:commoncoeff}
    \alpha_x=r_x+\lambda/x^{j+l}+O(h^{-j}L^{-l}),\qquad
            |\lambda|\ll Y^{j+l+1} h^{-j}L^{-l},
\end{equation}
with rational $r_x$ of bounded denominator, on a set
retaining $\gg Y_0 N_P^2$ of the given edges.

Use the functions and constants
\[
  A_{x,l}(m)=
   \begin{cases}
       (X/m)^l& l>0,\\
       -\log(m/(hx))& l=0 ,
   \end{cases}
 \qquad
   c_{jl}=
   \begin{cases}
       (-1)^j\binom{l+j-1}{j}& l>0,\\
       (-1)^j/j& l=0 .
   \end{cases}
\]
Their Taylor coefficient at order $j$ and center $hx$
is $c_{jl}X^l/(hx)^{j+l}$. Set
$\kappa=\lambda h^{j+l}/(c_{jl}X^l)$, so
$|\kappa|\ll Y^{j+1}$ by $h\asymp XL/Y$.
Subtract from $P_{x,l}$ the three polynomials
\[
     r_x m^j,\qquad
       \operatorname{Taylor}_{hx,j}(\kappa A_{x,l}),\qquad
       (\alpha_x-r_x-\lambda/x^{j+l})(m-hx)^j .
\]
The degree drops. The third term and the Taylor remainder,
multiplied by $a^l$, are bounded on the stated vertex
box, since $|m-hx|/(hx)=O_C(1/Y)$. On an edge both
Taylor expansions apply by \eqref{eq:location}. For
$l>0$ the functions $q^l A_{x,l}(qv)$ and
$p^l A_{z,l}(pv)$ coincide. For $l=0$ their difference
times $\kappa$ is a constant, which can be rounded to
an integer since the error allowance in this column is
$O(1)$. Thus \eqref{eq:column} is preserved, with a
new rational term and the same orders of error.

Continue until $j+l=0$ or the column is exhausted.
Round the final free constant to an integer. Summing
the recovered functions proves \eqref{eq:synch}. For
$l=0$ this is precisely the fixed-density mechanism
of V, Theorem A.14. The positive columns give the
additional polynomial in the ratio. The retained edges
give $\gg Y$ vertices. Restrict to one side and undo any
linear change from the preceding section.

\subsection{Making the horizontal coordinates agree exactly}

Let the current step be $r\ge1$. Replace $Y$ by the
finer resolution
\[
                            Y'=Y^{(D+1)r+1}.
\]
Tile each position interval by subintervals of lengths
comparable to $Z/Y'$ with centers $m_z$, keeping the
spacing interval unchanged. Because $Y'$ is a fixed power
of $Q$, these lengths are still $X^{1-o(1)}$. On each
such rectangle
\begin{equation}\label{eq:freeze}
           P_x-R_x-b_z-V(Xa/m_z)
\end{equation}
is a bounded polynomial in $m,a$, where $b_z$ is obtained
by rounding $T\log(m_z/(hx))$ to integers in each coordinate.
In fact the terms involving $T,V$ in \eqref{eq:synch}
vary by $O(Y^{D+1}/Y')$ in the position variable there.
The boundedness of $E_x$ suffices for this argument.
The triangle inequality and the pointwise bounds retain
$\gg Y'$ subrectangles with the required lower bound at
the new resolution.

In the abelian case use the rational phase on fixed
classes and freeze \eqref{eq:freeze} on a fixed subdivision.
The remaining $e(V(Xa/m_z))$ can be replaced by
$e(V(u))$ at cost $o(1)$, and incorporated in $W_i$.
We have reduced to a point as local space.

In the nonabelian case choose a rational linear section
$\iota$ of $\pi$. Write $S_z$ for \eqref{eq:freeze}.
Use the exact factorization
\[
           g_x=\exp(\iota S_z)\,\widetilde g_z\,
                         \exp(\iota(R_x+b_z)).
\]
Thus $\pi(\log\widetilde g_z)=V(Xa/m_z)$ exactly.
Split into fixed classes for the right factor and freeze
the left factor by bounded polynomial interpolation as
in Section~\ref{sec:horizontal}. Keep a contributing
piece per selected subrectangle. We can fix the resulting
lattice $\Gamma'$ among finitely many choices and retain
positive density. The local observable $\widetilde F_z$
still has the same central character $\xi$ since the
center commutes with the translations. In particular
the new lattice on the center is unchanged by conjugation.

Take the common polynomial map $g(v)=\exp(\iota V(v))$.
For $u_z=Xa/m_z$ the logarithmic coordinates of
\[
                              g(u)g(u_z)^{-1}
\]
are $O(Y^{r(D+1)}/Y')=O(1/Y)$ uniformly. Indeed in
the group law the two inputs have size $O(Y^{D+1})$
and their sum has size $O(Y^{D+1}/Y')$. The polynomial
has degree at most $r$ and vanishes on opposite inputs.
It follows by bounded Lipschitz norms and the order
of the factors that $g(u)\Gamma'$ can be replaced by
$g(u_z)\Gamma'$ at cost $o(1)$.

\subsection{Reducing the step}

Let $Z_G$ be the center of $G$. There exist finitely many
Lipschitz functions $\phi_d$ on $G/\Gamma'$ with
\[
         \phi_d(zv)=\xi(z)\phi_d(v)\quad(z\in Z_G),
                           \qquad\sum_d|\phi_d|^2=1.
\]
Indeed the central torus acts freely. On trivializing
charts of the resulting bundle multiply the character
of the torus coordinate by a smooth function supported
inside the base chart. Take a finite cover and normalize
by the square root of the everywhere positive sum of
squares.

Insert this identity at $g(u)\Gamma'$ and choose a
common $d$ at this level retaining a positive proportion
of the large sums. Keep $\phi_d(g(u)\Gamma')$ in the
common factor $W_i$ and in its conjugate make the
replacement by $u_z$. The local observable is now
\[
       \widetilde F_z(\widetilde g_z(m,a)\Gamma')
                          \ov{\phi_d(g(u_z)\Gamma')}.
\]
The pair of polynomial maps takes values in the connected
rational subgroup
\[
       K=\{(v,w)\in G^2:\pi(\log v)=\pi(\log w)\}.
\]
Its observable descends through the diagonal center
$\Delta Z_G$ because the characters cancel. The lattice
is the image of $K\cap(\Gamma')^2$, a lattice after
quotient by the rational central subgroup. All these
data have bounded complexity. In an iterated bracket
of length $r$ in the Lie algebra of $K$, corresponding
entries differ by an element of the derived algebra.
Replacing one by the other has zero effect since every
bracket of length at least $r+1$ vanishes. The two
coordinates of the bracket thus agree and are central.
The quotient has step at most $r-1$.

This strictly decreases the first induction parameter.
In earlier dimension reductions the step did not increase.
The degree bounds and powers of $Q$ used in each operation
remain fixed at the next one, and the common factor stays
of the form allowed in \eqref{eq:family}. We have proved
that any family \eqref{eq:family} gives one with a point
as local space, possibly at a finer resolution $Q^{A'}$.

%% file: frequencies.tex
\section{Moving an entire band of the Mellin transform}\label{sec:frequencies}

For a model $W$ of height zero, including its cuts and
periods, and an array $A$ define
\begin{equation}\label{eq:mellin}
   \cT_W A(i,t)=\sum_m\frac{(m/Z)^{-\mathrm{i}t}}m
                         \frac1L\sum_a A_i(m,a)W_i(m,a) ,
\end{equation}
with the domain $\Omega_i$ understood. Use any band
$\mathcal B=[-C Q^D,C Q^D]$ for fixed $C,D>0$.
Write $\|\cdot\|_{\mathcal B}$ for the norm with
square $\E_i\int_{\mathcal B}|\cdot|^2\dd t$.

If real points $x_j$ have spacing at least $\Delta$
and $I$ is an interval, the large sieve gives
\begin{equation}\label{eq:ls}
     \int_I\left|\sum_j c_j \exp(-\mathrm{i}tx_j)\right|^2\dd t
                      \ll (|I|+\Delta^{-1})\sum_j |c_j|^2 .
\end{equation}
For instance use duality, translating $I$ to the
origin. Bound each squared Fourier value by the mean
squared modulus on the interval of length $\Delta$
centered there plus the integral of the absolute derivative
of the squared modulus. Sum over disjoint intervals,
then use Plancherel and Cauchy--Schwarz.
In \eqref{eq:mellin} we have spacing $\gg1/Z$ and
$Q^D=X^{o(1)}$. Thus
\begin{equation}\label{eq:op}
              \|\cT_W A\|_{\mathcal B}\ll_W\|A\|_2
\end{equation}
by Cauchy--Schwarz in $a$. The same estimate holds
at each level with the corresponding norms.

\subsection{The two comparison identities}

For an admissible pair we claim
\begin{align}
    \E_{i,d,d'}\int_{\mathcal B}|\cT_W B(i,t)|^2
        |\omega(d)d^{-\mathrm{i}t}-\omega(d')(d')^{-\mathrm{i}t}|^2\dd t
                                                      &=o(1),     \label{eq:bandraw}\\
    \E_{i,d,d'}\int_{\mathcal B}|\cT_W A(i,t)|^2
        |1-(d/d')^{\mathrm{i}(t_i-t)}|^2\dd t
                                                      &=o(1)      \label{eq:bandmodel}
\end{align}
where in the second line $A$ is any model of heights
$t_i$. These are comparisons in a band which may grow
much faster than $Q^s$.

Write $G_i(t)$ for either transform, and $G_{i,d}(t)$
for the transform after insertion of $d^2\ind_{d\mid m,a}$
in the double sum. First
\begin{equation}\label{eq:insert}
     \E_{i,d}\int_{\mathcal B}|G_{i,d}(t)-G_i(t)|^2\dd t=o(1).
\end{equation}
A separate uniform $o(1)$ bound at each $t$ would be
insufficient. Partition $m$ in blocks of length $L$
and use their centers $m_j$, retaining these centers
also for the pieces at the ends. Freezing
$(m/Z)^{-\mathrm{i}t}$ there costs $O(Q^D/X)$ in each whole
sum, also with the mark by counting, and hence $o(1)$
in integrated square. For the difference after freezing
write $c_j$ for the coefficient of $(m_j/Z)^{-\mathrm{i}t}$.
Then
\[
                 |c_j|\ll1/X,\qquad \E_d|c_j|=o(1/X)
\]
uniformly. Indeed we may freeze $1/m$ and the power and
ratio factors in $m$ at relative normalization cost
$O(Q^{O(1)}/X)$, by the estimate in Section~\ref{sec:pairs}.
All cuts remain in place. Apply Proposition~\ref{prop:transfer},
part 3, or just Lemma~\ref{lem:grid} for a model.
The independent-copy collision probability is at most
$1/(2R)$ for large $X$ and the support is admissible.
Now use \eqref{eq:ls} at the $\gg1/X$ spacing of
$\log(m_j/Z)$ for $O(X)$ blocks. The expected sum of
squares is $o(1/X)$, which proves \eqref{eq:insert}.

For $B$ substitute $m=dv$, $a=db$. The rescaled transform is
\begin{equation}\label{eq:divided}
 \ov{\omega(d)}d^{\mathrm{i}t}G_{i,d}(t)
  =\sum_v\frac{(v/Z)^{-\mathrm{i}t}}v\frac dL
     \sum_b W_i(dv,db)
           \prod_j\ov{\omega_j(d)}C_j(d(v+\ell_j b)).
\end{equation}
Here $W_i$ is extended by zero outside $\Omega_i$.
The analogous expression for a model of height $t_i$
has the phase multiplier $d^{\mathrm{i}(t-t_i)}$ on the left,
the power $(v/Z)^{\mathrm{i}t_i}$ on the right, and the
height-zero factors of the model included in $W_i$.
The ratio $Xb/v$ is identical for the two divisors.

Both sides of \eqref{eq:divided} have bounded $L^2$
norm on the band uniformly, by \eqref{eq:ls} with
spacing $\gg d/Z$ and at most $O(L/d)$ summands in
the inner sum. The same holds for the model. Thus we
can assume $1/2<d'/d<2$ and that $d,d'$ agree modulo
all the bounded periods, with cost $o(1)$ in expected
square. Write $\rho=|1-d'/d|$. The change in the
$a$-cuts and in the prefactor $d/L$ costs
$O(\rho+d/L)$ in each inner average. The change in
the $m$-cuts costs $O(\rho+d/Z)$ in the sum of squared
changes of these averages weighted by $1/v$. These
estimates use counts of endpoints in the intervals
scaled by $1/d$ and $1/d'$. The errors vanish in
expectation.

For the model there is no other change. For $B$, by
telescoping and Cauchy--Schwarz in $b$, the remaining
weighted sum of squares of changes is at most a constant
times
\[
       \sum_j\sum_{n\ge1}
            \frac{|\ov{\omega_j(d)}C_j(dn)
                       -\ov{\omega_j(d')}C_j(d'n)|^2}{n} .
\]
Indeed for each $b\ll L/d$ use $n=v+\ell_j b\asymp v$.
This is $o(1)$ in expectation by \eqref{eq:comp}.
Apply \eqref{eq:ls} on the common variable $v$ at
spacing $\gg d/Z$. We obtain a difference of $o(1)$
in expected integrated square between the two rescaled
transforms. Undoing the marks by \eqref{eq:insert}
gives \eqref{eq:bandraw} and \eqref{eq:bandmodel}.

%% file: concentrated.tex
\section{Concentration and the last local means}\label{sec:concentrated}

Assume GRH. We will choose a center before taking the
projection in \eqref{eq:single}. This choice also separates
the hypothesis \eqref{eq:fail} from the construction of
the residual.

\subsection{One center for all tests}

For a height-zero model $W$ and a band $\mathcal B$ as
in Section~\ref{sec:frequencies}, put
\[
  \dd\mu_{W,\mathcal B}(t)=
       \ind_{\mathcal B}(t)\E_i|\cT_W B(i,t)|^2\dd t .
\]
Each such sequence of measures has bounded mass by
\eqref{eq:op}. We seek a residual with
\begin{equation}\label{eq:resenergy}
     \|\cT_W R_\bullet\|_{\mathcal B}=o(1)
                  \quad\text{for every such }W,\mathcal B .
\end{equation}
If every mass tends to zero, take $\tau=0$, $\Pi=0$
and $R_\bullet=B$. We already have \eqref{eq:resenergy}
in this case.

Otherwise fix one such sequence of measures $\mu_*$
of mass bounded below on a subsequence and work there.
Let $\tau$ be a median of its normalization to a probability.
Thus $|\tau|\le Q^{D_*}$ for some fixed $D_*$ by the
band restriction. By \eqref{eq:bandraw} this probability
satisfies \eqref{eq:randomt} for all admissible pairs,
also on every further subsequence. Lemma~\ref{lem:tight}
gives \eqref{eq:centertest} and concentration around $\tau$.

In fact for every $W,\mathcal B$ we have
\begin{equation}\label{eq:bothmeasures}
 \lim_{K\to\infty}\limsup_X
            \mu_{W,\mathcal B}\{|t-\tau|>K\}=0 .
\end{equation}
Apply the same lemma to the normalization of the
\emph{sum} $\mu_*+\mu_{W,\mathcal B}$, using a fixed
power bound large enough for both bands. Linearity in
the measure gives \eqref{eq:randomt} as before.
An interval of fixed sufficiently large radius around
the new median omits less than a quarter of the mass
of $\mu_*$ for large $X$. It must therefore contain
$\tau$. Concentration around the new median gives
\eqref{eq:bothmeasures}. The radius may depend on the
particular second test. No simultaneous extraction over
tests is needed.

For any height-zero model $D$ we also have
\begin{equation}\label{eq:tightmodel}
   \lim_{K\to\infty}\limsup_X
     \E_i\int_{\mathcal B\cap\{|t-\tau|>K\}}
              |\cT_W(M_\tau D)(i,t)|^2\dd t=0 .
\end{equation}
If a positive mass stayed at distance at least
$T_0\to\infty$ on a subsequence, use the primes of
\eqref{eq:primetest} for this $T_0$, with upper bound
large enough for the band and $|\tau|$. The expected
squared defect in \eqref{eq:bandmodel} for $t_i=\tau$
on this set is $2+o(1)$ uniformly, a contradiction.

\subsection{Projection after removing the power}

Here is a least-squares version of the projection in
T, Proposition 13.1. Put $B^*=M_{-\tau}B$. On a further
subsequence we can find $\Pi_0$ as in \eqref{eq:single}
such that
\begin{equation}\label{eq:orth}
            \ip{B^*-\Pi_0}{D}=o(1)
                \qquad(D\text{ any height-zero model}).
\end{equation}
The height-zero tests form an algebra upon taking
finite sums. This is the reason for removing the common
power first. Throughout this subsection, approximability
of a demodulated array means approximation using
\emph{only height-zero models}.

Exhaust the finite sums of height-zero models by nested classes
$\mathcal A_j$ bounding the number of terms, all complexity
and size parameters, periods and exponents by $j$. Include
zero. Each class has a fixed supremum bound. Sums, products,
complex conjugation and bounded scalar multiples at fixed
bounds lie in a class of fixed larger index. In particular
take an increasing $k(j)\ge j$ such that midpoints from
$\mathcal A_j$ lie in $\mathcal A_{k(j)}$. After extraction
\[
       e_j(X)=\inf_{A\in\mathcal A_j}\|B^*-A\|_2^2\to e_j
                         \quad(j\text{ fixed}),\qquad e_j\downarrow e .
\]
Choose $j(X)\to\infty$ sufficiently slowly for both
$e_{j(X)}(X)$ and $e_{k(j(X))}(X)$ to tend to $e$.
Choose an approximate minimizer $P^*$ at $j(X)$ with
error squared $e+o(1)$. For each fixed $j$ take approximate
minimizers $A_j$ with squared errors tending to $e_j$.
The midpoint with $P^*$ is in $\mathcal A_{k(j(X))}$
eventually. By the parallelogram identity
\[
                    \limsup_X\|P^*-A_j\|_2^2\le2(e_j-e).
\]
Thus $P^*$ is approximable in the sense of the norm
condition, though not yet known to be bounded pointwise.
Project pointwise onto the closed disk to obtain $\Pi_0$.
This preserves approximability. The projection is
$1$-Lipschitz and on the range of a fixed $A_j$ can
be uniformly approximated by polynomials in $z,\ov z$
by Stone--Weierstrass.

Projection can only improve the error since $|B^*|\le1$.
For any array $V$ approximable by height-zero sums we
have $\liminf\|B^*-V\|_2^2\ge e$. Indeed approximate
$V$ within $\alpha$ in limit superior by a fixed class,
use the triangle inequality and then let $\alpha$ tend
to zero.
Thus $\|B^*-\Pi_0\|_2^2\to e$. For any height-zero model $A$,
$\Pi_0+cA$ is approximable at each fixed scalar $c$.
Compare the errors for $c=\pm t,\pm \mathrm{i}t$ and let $t>0$
decrease. This gives $\ip{B^*-\Pi_0}{A}=o(1)$ as asserted.

Take $\Pi=M_\tau\Pi_0$. By \eqref{eq:tightmodel},
approximation by finite sums and \eqref{eq:op}, the
tail estimate in \eqref{eq:tightmodel} holds with
$\Pi$ in place of $M_\tau D$. By \eqref{eq:bothmeasures}
and the triangle inequality it holds also for
$R_\bullet=B-\Pi$. To prove \eqref{eq:resenergy} it
only remains to show that for fixed $K$
\[
         \E_i\sup_{|t-\tau|\le K}
                       |\cT_W R_\bullet(i,t)|=o(1) .
\]
Indeed the transforms are bounded in supremum norm.
For this display choose the frequency and scalar phase at
each level. In passing from \eqref{eq:mellin} to
\eqref{eq:orth}, the additional factor, up to conjugation,
is $(m/Z)^{-1-\mathrm{i}(t-\tau)}$. On $[1/4,8]$ approximate
these functions uniformly by step functions at any fixed
accuracy, using boundedly many intervals since $K$ is
fixed. Each term gives $o(1)$ by \eqref{eq:orth}.
Letting the accuracy improve proves the display and
\eqref{eq:resenergy}.

\subsection{From local means to energy}

After the reduction of Section~\ref{sec:descent}, the
only local tests in \eqref{eq:family} are box cuts and
periodic conditions. Write $Y=Q^A$ for the final resolution.
Select a common period and classes on a positive proportion
of the rectangles at each retained level. Discretize the
endpoints of $J_x/L$ on a fixed sufficiently fine mesh.
The errors are small by boundedness, and we can retain
one common spacing interval on $\gg Y$ rectangles.
Thus there is a height-zero model $W$, including the
common ratio factor, such that
\[
       g_i(m)=\frac1L\sum_a R_i(m,a)W_i(m,a),\qquad
                  \sum_x\left|\sum_{m\in I_x}g_i(m)\right|\gg Z
\]
on levels of probability bounded below. Normalize the
inner sums by phases $\gamma_x$ aligning them. In the
variable $v=\log(m/Z)$ use the weight equal to
$e^v\gamma_x$ when $Ze^v$ is in the real interval
spanning $I_x$, and zero elsewhere. The $\gamma_x$
are of modulus one. The factor $e^v$ here denotes the
real exponential. The weight has bounded supremum,
fixed compact support and $O(Y)$ jumps, with bounded
derivative between them.

Convolve with a nonnegative kernel of integral one,
Fourier support $[-C Y,C Y]$ and first absolute moment
$O(1/(C Y))$, for instance a scaled fourth power of
the sinc function. This costs $O(1/C+Y/Z)$ in the
pairing with $g_i(m)/m$. In fact translation by $v'$
touches $O(Z|v'|+1)$ sampled points per jump, and
the derivative controls changes elsewhere. The smoothed
weight has bounded $L^2$ norm. Fixing $C$ sufficiently
large, Fourier inversion and Cauchy--Schwarz give
\[
                     \int_{|t|\le C Y}|\cT_W R_\bullet(i,t)|^2
                                                  \dd t\gg1
\]
on these levels. This contradicts \eqref{eq:resenergy}
and proves Proposition~\ref{prop:nolocal}. All steps of
this proposition are independent of \eqref{eq:fail}.

%% file: high.tex
\section{Large heights in the original cubes}\label{sec:high}

It remains to bound the height in \eqref{eq:single}
when the projection is needed. We no longer use the rectangles
at finer resolutions. In the original position cubes,
a ratio factor can oscillate at least as rapidly as
the power of $m$. We need to prevent cancellation of
the phase of that power by the orbit in the ratio.

\subsection{Continuous separation}

Let $v\in\R$, $\mathbf z\in\R^s$, and let $g(v,\mathbf z)$
range over group polynomials of bounded degree on a
fixed nilmanifold $G/\Gamma$, with
$g(0,\mathbf z)$ independent of $\mathbf z$. For real
polynomials $P(\mathbf z)$ of bounded degree assume
the largest absolute nonconstant coefficient tends to
infinity. Then on every fixed compact box $\mathcal B$
\begin{equation}\label{eq:continuous}
     \int_{\mathcal B} F(g(v,\mathbf z)\Gamma)
                     e(P(\mathbf z))\dd v\dd\mathbf z=o(1)
\end{equation}
for uniformly bounded, uniformly Lipschitz observables.
We require no bound for the coefficients of $g$ and
the box need not meet $v=0$.

Here is a continuous horizontal criterion using just
the one-variable result \cite[Theorem 2.9]{GT}.
Suppose a polynomial $h(\mathbf x)$ into a fixed group
has a zero-Haar-mean observable, with fixed Lipschitz
and size bounds, whose integral on a fixed real box
has modulus bounded below. There is a nonzero horizontal
character of bounded size such that the real polynomial
of its composition with $h$ has \emph{bounded nonconstant
coefficients}. To see this let $d\ge1$ bound the ordinary
degree in exponential coordinates and take
$b_j=(d+1)^{j-1}$ for the coordinates of $\mathbf x$.
Make the translation
\[
            \mathbf x\mapsto
               \mathbf x+\epsilon(t^{b_1},\ldots,t^{b_n})
                         \qquad(0\le t\le1).
\]
For fixed $t$ the integral changes by $O_{\mathcal B}(\epsilon)$
by the change of domain. Take $\epsilon$ fixed and
sufficiently small. After averaging in $t$, some
$\mathbf x$ in the box gives a curve integral of modulus
bounded below. The degree on this curve is bounded.
Sample at $t=k/N$, $1\le k\le N$. We may choose $N$
as large as necessary after the coefficients are given,
both for the integral approximation and so that for
every character within the bound of the one-variable
theorem the nonconstant binomial coefficients in $k$
are less than $1/4$ in absolute value before reduction
modulo one. This is possible since the bounds on the
characters are independent of $N$. For the character
given by the theorem the nearest integers are thus
zero, with errors $O(N^{-j})$ at degree $j$. Returning
to $t$ gives bounded nonconstant coefficients.
Distinct monomials in the variables added to $\mathbf x$
give distinct powers of $t$ by uniqueness in base $d+1$.
Thus every nonconstant coefficient after translation
and scaling is bounded. Undo these two changes, with
$\mathbf x$ bounded and $\epsilon$ fixed. This proves
the criterion.

If \eqref{eq:continuous} fails, apply the criterion
in $G/\Gamma\times(\R/\Z)$ to $(g,P)$ with the circle
character in the observable, giving Haar mean zero.
After extraction a fixed nonzero pair $(\xi,b)$ gives
\[
                      \xi(\log g(v,\mathbf z))+bP(\mathbf z)
\]
with all nonconstant coefficients bounded. Evaluate
the polynomial at $v=0$. The hypothesis on $g$ forces
$b=0$, so $\xi\ne0$. This is impossible if $G$ is
trivial. Otherwise write $\xi(\log g)=d k+S$ with
$k$ integral and $S$ of bounded coefficients, where
$d$ generates $\xi(\log\Gamma)$. Choose $U$ with
$\xi(U)=1$ and $\exp(dU)\in\Gamma$. The polynomial
\[
                       g_1=\exp(-SU)g\exp(-dkU)
\]
is in the connected rational kernel and $g_1(0,\mathbf z)$
is still independent of $\mathbf z$. The right factor
disappears modulo the lattice. Freeze the left translation
on fixed small boxes. On the kernel with its induced
lattice we have bounded Lipschitz observables, so
induction on dimension, taking the subdivision error
sufficiently small, proves \eqref{eq:continuous}.
We can include any weights approximable in $L^1$ at
fixed accuracy by a fixed finite list of box step functions.

\subsection{An estimate uniform in the level}

Let $A$ be a model with $|t_i|/Q^s\to\infty$ uniformly
where it is nonzero. For any disjoint position intervals
$I\subset[Z/4,8Z]$ of lengths comparable to $Z/Q$,
\begin{equation}\label{eq:high}
        \frac1Q\sum_I\frac1L\sum_{1\le a\le4L}
                \|A_i(\cdot,a)\|_{U^s(I)}^{d_s}=o(1)
\end{equation}
uniformly in $i$. It suffices for $a/L$ bounded away
from zero, with $b=\lfloor\lambda Z/Q\rfloor$ for every
fixed small $\lambda>0$, to show
\begin{equation}\label{eq:slide}
        \frac1Z\sum_{x\in\Z}
           \|A_i(\cdot,a)\|_{U^s(x+[b])}^{d_s}=o(1)
\end{equation}
by zero extension. Indeed use \eqref{eq:paving} on
the disjoint intervals, then H\"older, and let $\lambda$
decrease. The cost of $a/L$ near zero is arbitrarily
small. Sliding here avoids a weight depending on the
position within each of the original intervals.

Fix such a spacing $a$ and abbreviate $t=t_i$.
Expand \eqref{eq:slide} in the base $m$ and steps
$h_1,\ldots,h_s$. The number of starts containing a
given cube is exactly $(b-\sum_j|h_j|)_+$, since the
range of the vertex displacements has length
$\sum_j|h_j|$. By the cube count we thus have a bounded
multiple of a normalized sum in $m/Z,\mathbf h/b$ on
a fixed compact set away from $m/Z=0$, with weight
$(1-\sum_j|h_j|/b)_+$.
Separate the bounded residue classes of $m,\mathbf h$.
Replace the position cuts on all vertices by the cuts
at the base at cost $O_s((b+1)/Z)=o(1)$ by counting
near their endpoints. Before cuts, the Lipschitz bounds
in the scaled coordinates are $O(Q^{O(1)})$ on a slightly
larger compact set, as in Section~\ref{sec:pairs}.
Since $Z,b=X^{1+o(1)}$, Riemann summation on each
class with its density costs $o(1)$.

In each integral set
\[
                      v=\frac{Xa}m,\qquad z_j=\frac{Qh_j}m .
\]
Then $v$ stays bounded and bounded away from zero.
The inverse change is $m/Z=(a/L)/v$ and
$h_j/b=(a/L)z_j Z/(v Q b)$ with $Qb/Z\to\lambda$.
The Jacobian, triangular weight and domain indicators
are therefore approximable as required after extraction
of $a/L$ and the cut endpoints. In detail, after
extending to a compact box in the new variables they
converge in $L^1$ along this extraction by dominated
convergence, with limiting boundaries of measure zero.

The power factors give the phase in radians
\[
            t\sum_{\nu\in\{0,1\}^s}
                       (-1)^{|\nu|}\log(1+\nu\cdot\mathbf z/Q).
\]
Taylor expansion to a fixed degree larger than $D+s+1$
for $|t|\le Q^D$ costs $o(1)$ uniformly. All degrees
below $s$ cancel. The coefficient of $z_1\cdots z_s$
has modulus $(s-1)!\,|t|/Q^s\to\infty$, since only the
term using all coordinates contributes to it.

The group arguments at the vertices are
\[
                      g_i\left(\frac{v}{1+\nu\cdot\mathbf z/Q}\right).
\]
In their exponential coordinates expand the denominators
also, to sufficiently high fixed order. This costs
$o(1)$ in the observables. Indeed the coordinates have
size $O(Q^{O(1)})$ and the logarithm of the group
difference by right multiplication by the inverse is
polynomial in the two lists of coordinates and vanishes
on the diagonal. Thus a fixed power of $Q$ times the
coordinate error suffices, and the order can be taken
above all these powers. In the polynomial so obtained
every term involving $\mathbf z$ has a factor $v$.
At $v=0$ the product group argument is independent of
$\mathbf z$. Use \eqref{eq:continuous} on the product
of the $d_s$ spaces, with conjugations at odd vertices
and the real phase divided by $2\pi$. This gives
\eqref{eq:slide}. The subsequence argument gives
uniformity by applying it to any sequence of failures.

%% file: closing.tex
\section{Returning to the position cubes}\label{sec:closing}

We now prove Theorem~\ref{thm:inverse}. Take the arrays of
Proposition~\ref{prop:transfer} and apply
Proposition~\ref{prop:nolocal}. We show that
\eqref{eq:direction} forces the second alternative
\eqref{eq:centertest} with $|\tau|\ll Q^s$. The latter
bound uses the original order $s$, regardless of
the resolutions used to reach \eqref{eq:resenergy}.

\subsection{One substitution}

Suppose the construction gave $\Pi=0$ or, on a
subsequence, $|\tau|/Q^s\to\infty$.
In the cube expansion of \eqref{eq:direction} replace
only $B_i(m,a)$ at the base by $\Pi_i(m,a)+R_i(m,a)$,
keeping its residue condition. Every other vertex is
unchanged. When $\Pi$ is nonzero, approximate $\Pi_0$ at any fixed
accuracy $\alpha>0$ in \eqref{eq:inner} by a finite sum
of height-zero models. Multiply it by $M_\tau$.
The total cost of this substitution in limit superior
is $O(\alpha)$, since the blocks are disjoint, the other
factors are bounded, and each base occurs in at most
$O_s(w^s)$ cubes. Indeed the resulting bound for an
error array is a constant times its $L^1$ norm in
\eqref{eq:inner}. For each of the finitely many terms
apply the mixed cube inequality on the position block
at fixed $a$. The other norms are at most one.
The height in every term is $\tau$. By \eqref{eq:high}
and H\"older the average of the remaining norm tends to
zero, with the base class included in the model. Let
$\alpha$ tend to zero.

For $R_i$ use \eqref{eq:mixed} on $I\times[1,4L]$,
with the base function
$R_i(m,a)\ind_{m\equiv r\bmod M}$ divided by two.
At every other vertex the individual factors are
evaluations of $C_j$ at \eqref{eq:away} with $c=\ell_j$,
and the classes and interval cuts use $c=0$. All
normalizations agree up to bounded factors. If the
average joint norm were bounded below along a subsequence,
then on levels of probability bounded below there
would be $\gg Q$ blocks with this property, with a
choice of class per block. The inverse statement after
\eqref{eq:mixed} would give \eqref{eq:family} with $Y=Q$
and $W_i=1$, the class included in the test. This
contradicts Proposition~\ref{prop:nolocal}.

Both contributions to \eqref{eq:direction} thus tend
to zero. The contradiction gives a nonzero projection and rules out
an unbounded sequence $|\tau|/Q^s$, by extraction.

\subsection{The arithmetic conclusion}

Now impose \eqref{eq:fail}. The arithmetic argument at
the end of Lemma~\ref{lem:tight} applies directly to
\eqref{eq:centertest} at this height and gives a
contradiction. Thus we have \eqref{eq:common}
by Section~\ref{sec:reduction}. Returning to the original
data, we now apply Theorem 2.2 and the end of Section 16
of R to obtain \eqref{eq:conclusion} with
\begin{equation}\label{eq:margin}
                             \min_j\cA_j\gg1 .
\end{equation}
This finishes the inverse theorem. All these bounds are
uniform in the sense stated there, since failure with
successively increasing bounds would give exactly the
sequence used for the contradiction.

%% file: realization.tex
\section{Realizing the parameters by twists}\label{sec:realization}

We return to the notation of Sections~\ref{sec:question}
and~\ref{sec:choice}. We begin the proof of sufficiency in
Theorem~\ref{thm:choice}. There are two changes of
parameters in this construction. The correction
\eqref{eq:correction} makes each one-variable scalar
large. The completed multiplicative functions are then
used with a new cutoff to compute a local profile.
We check which conditions survive these changes.

\subsection{The primes that decide nonvanishing}

Assume \eqref{eq:conclusion}. Fix the characters by
extraction. Let $E$ be a finite set of primes containing
all those up to $10k$ and all those dividing $M$,
any conductor or slope, or any $a_i b_j-a_j b_i$
with $i\ne j$. Write
$\mathcal Z_E=\prod_{p\in E}\Z_p$ with Haar probability.
In $P$ from \eqref{eq:profile} the part on these coordinates
is, for all large $X$,
\begin{equation}\label{eq:finite}
 P_E(v)=\psi(v)\prod_{p\in E}\prod_j
  f_j(p^{v_{j,p}})\eta_{j,p}^{v_{j,p}}\chi_{j,p}(u_{j,p}),
                 \qquad \eta_{j,p}=\ov{\Theta_j(p)}p^{-\mathrm{i}t_j},
\end{equation}
where $v_{j,p}=v_p(L_j(v))$, $u_{j,p}=p^{-v_{j,p}}L_j(v)$
in the $p$-coordinate, with trivial unit characters as
needed. Sets where a valuation is infinite have measure
zero. We keep $\psi$ jointly on $E$, without requiring
it to factor.

The remaining coordinates separate. At $p\notin E$
the divisibilities of the forms are disjoint, and the
probability of any valuation at least two is $O_k(p^{-2})$.
Hence the local mean $C_p$ satisfies
\[
    \log|C_p|=
       -\frac1p\sum_{j:p\le z_j}
           (1-\Re(f_j(p)\ov{\chi_j(p)}p^{-\mathrm{i}t_j}))+O_k(p^{-2})
\]
by $|1-C_p|\le2k/p$, as in R, (17.4). Thus
$\prod_{p\notin E}|C_p|\gg1$ by \eqref{eq:conclusion}.
The cube norms multiply over independent coordinate
groups and dominate the modulus of the mean. Consequently
\begin{equation}\label{eq:profcomp}
          \|P\|_{U^s(\bZ)}\asymp\|P_E\|_{U^s(\mathcal Z_E)} .
\end{equation}
The same proof works with other cutoffs tending to
infinity within the distance bounds.

For $s\ge2$ the lower bound in \eqref{eq:profcomp} is
equivalent to
\begin{equation}\label{eq:support}
                   \int_{\mathcal Z_E}|P_E(v)|\dd v\gg1 .
\end{equation}
Indeed retain just one vertex for necessity. Conversely
discard valuations above a sufficiently large fixed cap
at a uniformly small cost, by counting in $\Z_p$ since
the slopes are nonzero. The remaining set is a union
of a bounded number of fixed classes on each of which
the whole expression is constant. One class has both
mass and modulus bounded below. Its indicator has Fourier
cost one, so a Fourier coefficient of $P_E$ is bounded
below in modulus. It is controlled by $U^2$ and hence
by $U^s$. This also explains the meaning of the support
test in Section~\ref{sec:choice}. For $s=1$ it is the
unrestricted mean of $P_E$ that matters.

\subsection{The real integral}

Put $M_l=X^{-l}\sum_j t_j\beta_j^l$ for $0\le l<k$.
Uniformly on $1\le v\le2+2/X$, up to an additive
constant independent of $v$, we have
\begin{equation}\label{eq:realtaylor}
          \Phi(Xv)=M_0\log v+
             \sum_{l=1}^{k-1}\frac{(-1)^{l-1}M_l}{l v^l}
                              +O(\mH_X(\bft)/X).
\end{equation}
This holds also after any fixed number of derivatives
in $v$, by Vandermonde inversion giving
$|t_j|\ll X^{k-1}\mH_X(\bft)$ and Taylor expansion of
$\log(1+\beta_j/(Xv))$. In particular on a length $H$
interval the phase has bounded derivative of order $s$
in the rescaled coordinate, by \eqref{eq:conclusion}.

For $s\ge2$ subtract the Taylor polynomial of degree
$s-1$ at the left endpoint. This leaves the norm
unchanged. The remaining phase and first derivative
are uniformly bounded in the scaled coordinate on
$[0,1]$. The exponentials form a relatively compact
family for uniform convergence and every limit has
modulus one. Its $U^s$ norm is positive since a nonzero
Fourier coefficient after zero extension to a sufficiently
large circle is controlled by that norm. By continuity
the norms are bounded below. A length $H$ interval
containing $x$ is available at each $x$, so
$\cR_{s,H}(\Phi)\gg1$.

For $s=1$ we have $|\Phi'|\ll1/H$. If $H\le X/4$,
at any point take two intervals starting or ending
there, on the longer available side, of lengths $H$
and $H+\lfloor\epsilon H\rfloor$. For fixed sufficiently
small $\epsilon>0$ the integral over their difference
has modulus $\gg\epsilon H$ by the derivative bound.
One of the means thus has modulus bounded below. For
$X/4<H\le(1-\gamma)X$ with $\gamma>0$ fixed, use
the full interval $J_X$ and the interval shortened
at one end by $\lfloor\epsilon X\rfloor$, taking
$\epsilon$ small in terms of $\gamma$ and the derivative
bound. The same argument works for all points in the
common part. This proves the asserted automatic lower
bound when $\limsup H/X<1$.

If $H/X\to1$, all the real means at order one differ
from the full mean by $o(1)$. For one site this mean
has modulus $|2^{1+\mathrm{i}t_1}-1|/|1+\mathrm{i}t_1|+o(1)$ by
\eqref{eq:realtaylor}, bounded below for bounded
$t_1$. We give the different outcome for two sites
after proving sufficiency.

\subsection{Extending the functions beyond the given primes}

Assume \eqref{eq:three}. Extract limits of each
$\log y_j/\log X$. At one site, omitting the index,
the triangle inequality gives
$\cA\le X^{-1}\sum_{n\le X} h(R_y(n))$. Thus
\begin{equation}\label{eq:penalty}
                  \sum_{y<p\le X}(1-h(p))/p\ll1
\end{equation}
by the variance calculation of Section~\ref{sec:reduction}.
R, Proposition 4.2, gives a choice of $\theta$ in a
fixed finite set with
\[
       \left|\frac1X\sum_{n\le X}
             g(S_y(n))h(R_y(n)) R_y(n)^{\mathrm{i}\theta/\log y}\right|
                                                         \gg1 ,
\]
with $g$ as in \eqref{eq:maximum}. Its hypothesis on
$g$ follows from the distance bound, since $g$ is one
at primes at most $z^\circ$ and agrees with the normalized
prime data up to $y$ above $z^\circ$. If $\log y=o(\log X)$
take $\theta=0$ by R, Theorem 1.3(2).
Consequently $T=t+\theta/\log y=t+O(1/\log X)$ along
this subsequence.

Use $B(d)=\chi(d)d^{\mathrm{i}T}$. The whole $F$ in
\eqref{eq:reading} is now multiplicative and
$\cD(F,\chi n^{\mathrm{i}T};X)\ll1$ by \eqref{eq:penalty} and
$\sum_{p\le y}(\log p)^2/p\ll(\log y)^2$.
With $K(n)=F(n)\ov{\Theta(n)}n^{-\mathrm{i}T}$ and
$z'=\exp((\log X)^{1/3})$, R, (17.2), gives
\begin{equation}\label{eq:scalar}
                m'=\frac1X\sum_{n\le X} K(R_{z'}(n)),\qquad |m'| \gg 1 .
\end{equation}
Indeed the large scalar just chosen is the one at
$z^\circ$ before the change of cutoff. Its extra
phase $R_{z^\circ}(n)^{\mathrm{i}(T-t)}$ may be replaced by
$X^{\mathrm{i}(T-t)}$ at mean cost $O(|T-t|(1+\log z^\circ))=o(1)$.
The remaining Euler product in the change to $z'$
has modulus at most one. We have used the freedom
to test the completed $F$ with threshold $X$ and
$F$ itself on the new cofactor.

At all sites use this new threshold and cutoff $z'$,
and put
\[
        P'(v)=\psi(v)\prod_j\Theta_j(L_j(v))K_j(S_{z'}(L_j(v))),
             \qquad \widetilde\Phi(x)=\sum_j T_j\log L_j(x).
\]
On the fixed coordinates $E$ the bounded valuations
receive only an $o(1)$ perturbation and the others cost
arbitrarily little. Off $E$ the distance bounds for
the completed functions give the same product lower
bound as before. Thus $\|P'\|_{U^s(\bZ)}\gg1$ also at
order one. The new phase differs from the old by a
constant and $o(1)$ uniformly on the dyadic interval,
so the real lower bound persists.

To finish the construction we will use the local
profile at order one for the completed functions after
removing their powers. We do this in
Section~\ref{sec:witness} to obtain also the polynomial
correlations of Corollary~\ref{cor:witness}.

\subsection{An exact cancellation with two forms}

For each integer $N\ge40$ there are
$r\in[3/5,3/4]$ and $|\theta|\le1/10$ such that, putting
\[
                t=\frac{2\pi N+\theta}{\log 2-r/2},
                         \qquad \phi_r(v)=\log v+r/v ,
\]
one has
\begin{equation}\label{eq:zero}
                      \int_1^2 e^{\mathrm{i}t\phi_r(v)}\dd v=0 .
\end{equation}
Here $N$ is independent of $X$. To prove the assertion set
$D=\log 2-r/2$, $W=(\phi_r-r)/D$ and
$A=1/\phi_r'=v+r+r^2/(v-r)$. Then
\begin{align*}
      \mathrm{i}t e^{-\mathrm{i}tr}\int_1^2 e^{\mathrm{i}t\phi_r(v)}\dd v
         &=\frac4{2-r}e^{\mathrm{i}\theta}-\frac1{1-r}+E,\\
      E &=-\int_1^2 A'(v)e^{\mathrm{i}(2\pi N+\theta)W(v)}\dd v .
\end{align*}
Both $|E|$ and $|\partial_\theta E|$ are at most $164/t$.
Indeed $0<A\le4$ by convexity and the endpoint values,
$|A'|\le8$, $\int_1^2|A''|\le9$, so
$|AA'|\le32$ and $\int_1^2|(AA')'|\le100$.
One more integration by parts gives the bound including
a boundary cost of at most $64/t$. For the derivative
the added factor $\mathrm{i}W$ saves the boundary term at one
and costs at most $32\int_1^2 W'/t=32/t$ in the integral.

Now $t>625$, so $164/t<0.263$. The imaginary part of
the normalized integral has opposite signs at
$\theta=\pm1/10$, since $(20/7)\sin(1/10)>0.28$,
and has positive $\theta$ derivative. Thus it vanishes
at a unique continuous $\theta(r)$ in the given range,
by compactness and uniqueness. The real part of the
main term is greater than $0.34$ at $r=3/5$ and at
most $-0.8$ at $r=3/4$ uniformly in this range of
$\theta$. The intermediate value theorem gives
\eqref{eq:zero}.

Fix one such $r,t$ and put $u=rt$. Use $n,n+1$ with
\[
    f_1(n)=n^{\mathrm{i}(t-uX)},\qquad f_2(n)=n^{\mathrm{i}uX},\qquad y_1=y_2=X,
                   \qquad h_1=h_2=\psi=1 .
\]
The indicated heights with trivial characters give
zero distances, both maxima $1+o(1)$, $P=1$ and
normalized moments $t,u$. Yet for any weights the product
agrees in mean absolute error $o(1)$ with
\[
        B_1(1)B_2(1)X^{\mathrm{i}t}
                \exp\big(\mathrm{i}(t\log(n/X)+uX/n)\big) .
\]
Indeed only $o(X)$ arguments have a prime factor above
$X$, and $X\log(1+1/n)=X/n+O(1/X)$. By \eqref{eq:zero}
and Riemann summation every choice gives
$\cN_{1,H}(A)=o(1)$ for $H/X\to1$. At each fixed order
$s\ge2$ the constant weights one give a positive lower
bound by the nonzero continuous limit up to phase.
For two other prescribed roots one can solve
$t_1+t_2=t$, $\beta_1t_1+\beta_2t_2=uX$ and use
\eqref{eq:realtaylor} in exactly the same way.

%% file: witness.tex
\section{The phase of the local means}\label{sec:witness}

At present we have constructed multiplicative observations
$F_j$ with $B_j$ as in \eqref{eq:weights}. Both the
one-variable scalars \eqref{eq:scalar} and the profinite
and real factors are large. We now extract one additive
character and use it on all the intervals.

\subsection{From absolute to complex means}

We use the following elementary observation twice. The
auxiliary block length must be chosen in the range of
the available profile.

\begin{lem}\label{lem:complex}
Let $D$ be bounded on $J_X$ and let $b_0,H_0$ be positive
integers with $b_0\to\infty$, $b_0=o(H_0)$,
$H_0\le|J_X|$. Write $I_t=t+[b_0]$. Suppose
\[
  \E_{J_X}D=c_X+o(1),\qquad
  \frac1X\sum_{t:I_t\subset J_X}
              \left|\,|\E_{I_t}D|^2-|c_X|^2\right|=o(1).
\]
Then $\cV_{H_0}(D-c_X)=o(1)$.
\end{lem}

\begin{proof}
The average of the sliding means themselves, normalized
by $X$, is $c_X+o(1)$ by dropping ends of cost $O(b_0/X)$.
Expanding the square gives
\[
      \frac1X\sum_t G(t)^2=o(1),\qquad
                    G(t)=|\E_{I_t}D-c_X|
\]
with $G$ zero at other starts.

For every subinterval $J\subset I\subset J_X$, replacing
the summands by their sliding means except at the ends
gives
\[
                    \left|\sum_{n\in J}(D(n)-c_X)\right|
                           \le\sum_{t\in I}G(t)+O(b_0).
\]
Indeed a shift by any integer in $[b_0]$ costs $O(b_0)$
in the sum, including the removal of starts too near
the end of $J_X$. Summation by parts gives this same
bound for the weighted sum in the definition of $\cV_{H_0}$.
After division by $|I|$ the first term is controlled
by the centered maximal function of $G$ at $x$, up to
a constant depending on $C_0$. The $\ell^2$ maximal
inequality and $b_0/H_0=o(1)$ give the claim.
\end{proof}

By the class argument for \eqref{eq:support} the completed
profinite factor $P'$ has a Fourier coefficient of modulus
bounded below at some rational $\xi$ of bounded denominator.
We can fix $\xi$ by extraction. At order one we may take
$\xi=0$ by \eqref{eq:three} and Section~\ref{sec:realization}.
Set
\[
    D(n)=A(n)\exp(-\mathrm{i}\widetilde\Phi(n))e(-\xi n),\qquad
    c_X=\left(\prod_j m'_j\right)
                   \int_{\bZ}P'(v)e(-\xi v)\dd v .
\]
Thus $|c_X|\gg1$. For every $H_0\to\infty$,
$H_0\le |J_X|$, we claim
\begin{equation}\label{eq:complex}
                   \cV_{H_0}(D-c_X)=o(1).
\end{equation}
The choices of the weights and $\xi$ have
already been made independently of this length.

Use \cite[Theorems 4.1 and 7.2]{E} with $\alpha=1$,
threshold $X$ and the multiplicative functions
$F_j(n)n^{-\mathrm{i}T_j}$, taking these same functions on the new
cofactors. Use the periodic weight $\psi(n)e(-\xi n)$
and the pairs $(\chi_j,0)$. The conductors and distances
are bounded by Section~\ref{sec:realization}. The real
phase is zero and the scalars are exactly $m'_j$, since
the character in the scalar acts only on a number coprime
to its conductor. The full mean of $D$ is $c_X+o(1)$.
For $b_0=\lfloor\sqrt{H_0}\rfloor$ and $I_t=t+[b_0]$
the order-one profile gives
\[
    \frac1X\sum_{t:I_t\subset J_X}
              \left|\,|\E_{I_t}D|^2-|c_X|^2\right|=o(1).
\]
Lemma~\ref{lem:complex} proves \eqref{eq:complex}.

\subsection{One polynomial, including the left endpoint}

Let $s\ge2$, $H\le l=|I|\le CH$, $b=\min I$. Define
\[
           R(v)=\widetilde\Phi(b+lv)-D_b(b+lv),\qquad 0\le v\le1
\]
with $D_b$ as in Corollary~\ref{cor:witness}.
We have $\|R\|_{C^2}\ll_C1$ and
$\sup|R^{(s+1)}|\ll_C1/Q$ by \eqref{eq:realtaylor},
the moments for $\mathbf T$ and Taylor's theorem.
For any bounded real $\Delta_I$ the complex average in
\eqref{eq:witness} equals
\begin{equation}\label{eq:localreal}
          c_X\int_0^1\exp(\mathrm{i}R(v)-\mathrm{i}\Delta_I v)\dd v
                                      +\text{error}
\end{equation}
where the mean over $x$ of the supremum of the absolute
error over these intervals tends to zero. Indeed apply
\eqref{eq:complex} with $H_0=H$ to the sampled exponential
divided by a fixed bound on one plus its variation,
and use Riemann summation. The error is uniform over
all choices of $\Delta_I$ in a fixed bounded range.

If $H=o(X)$ then $R(v)=a v^s+O_C(1/Q)$ for bounded real
$a$. The integral $\int_0^1 e^{\mathrm{i}a v^s}\dd v$ never
vanishes. For $a>0$ the imaginary part has the sign of
\[
                    \int_0^a t^{1/s-1}\sin t\dd t>0 .
\]
Pair each negative half-period, even if incomplete, with
the preceding positive one and use strict decrease of
the weight. Use conjugation for $a<0$ and the value one
at zero. By compactness the modulus is bounded below on
bounded ranges of $a$. This proves the bound for the
integral in \eqref{eq:localreal} with $\Delta_I=0$.

For all lengths take $\Delta_I=R(1)-\Lambda$ with
$\Lambda=(2m+1)\pi$. Put $F(v)=\exp(\mathrm{i}(R(v)-vR(1)))$,
so $F(0)=F(1)=1$ and $\|F\|_{C^2}\ll_C1$. Two integrations
by parts give
\[
              \int_0^1 e^{\mathrm{i}\Lambda v} F(v)\dd v
                            =-2/(\mathrm{i}\Lambda)+O_C(\Lambda^{-2}) .
\]
Take $m$ sufficiently large and fixed. Since $|c_X|\gg1$,
either bound on the real integral gives the desired
correlations for all the indicated intervals outside
$o(X)$ points $x$. The test phase has degree less than
$s$, so the lower bound gives $\cN_{s,H}(A)\gg1$.
This proves sufficiency at these orders, and will give
Corollary~\ref{cor:witness} once necessity is proved.

\subsection{Order one}

Now $\xi=0$. On intervals of length $O(H)$,
$\exp(\mathrm{i}\widetilde\Phi)$ has bounded variation by the
derivative bound. Thus \eqref{eq:complex} and Riemann
summation approximate the mean of $A$ by $c_X$ times
the mean of this exponential on $I^*$, with mean
supremum error $o(1)$. If $Q$ is bounded, this covers
all intervals and we use the real lower bound in
\eqref{eq:three}. If $Q\to\infty$, the two lengths
in the argument of Section~\ref{sec:realization} already
suffice at every point. These alternatives after extraction
give sufficiency also at order one.

%% file: necessity.tex
\section{When a nonzero class suffices}\label{sec:necessity}

Suppose some given weights yield
$\cN_{s,H}(A)\gg1$ on a subsequence. By
Section~\ref{sec:closing} select pairs satisfying
\eqref{eq:conclusion} and \eqref{eq:margin}. We must
obtain the two other lower bounds of \eqref{eq:three},
possibly by changing the pairs.

First \eqref{eq:support} holds. Indeed the lower bound
on the local norms gives a lower bound on the global
mean modulus, by \eqref{eq:paving} and the argument
of Section~\ref{sec:reduction} with sufficiently small
$\eta$, also when $Q$ is bounded. At an integer $n$
we have $|A(n)|\le |P_E(n)|$ for large $X$ since
$y_*\to\infty$. Truncate the valuations at fixed large
caps and count on the resulting fixed classes. The cost
of discarded valuations is arbitrarily small in both
measures. This proves \eqref{eq:support}. For $s\ge2$
Section~\ref{sec:realization} now gives both required
bounds. This proves necessity at these orders and hence
Corollary~\ref{cor:witness}.

Let $s=1$. If \eqref{eq:threshold} holds,
use T, Theorem 2.1, on the original weights, absorbing
$h_j$ in $B_j$. Indeed the individual heights are at
most a fixed power of $X$ by \eqref{eq:conclusion}
and their sum has modulus at most $C Q$. Use the
profile there with sum bound $\max(1,C Q)$, which
does not affect the growth condition. The cutoffs
are exactly \eqref{eq:trim}. The formula approximates
$|\E_I A|^2$ by the product of squared moduli of
one-variable scalars, the profinite mean and the real
mean on $I^*$, with mean supremum error $o(1)$.
Since all factors are bounded, a positive lower bound
for $\cN_{1,H}(A)$ implies both lower bounds in
\eqref{eq:three} by Jensen's inequality.

After extraction the other possibilities are
\begin{align}
        &y_a\le(\log(2Q))^C\quad\text{at some site }a,
                                                      \label{eq:oneslow}\\
 \text{or}\quad
        &y_a,y_b\le(\log X)^C
                           \quad\text{at distinct sites }a,b .     \label{eq:twoslow}
\end{align}
Here $C$ is fixed, and \eqref{eq:oneslow} implies
$Q\to\infty$. In these ranges a prescribed profile
can fail. We show that the freedom to choose the
parameters lets us use just \eqref{eq:support}.
The argument extends the two-site adjustment of
R, Section 18, to a joint periodic constraint.

\subsection{A local multiplier}

Extract limits of the data in \eqref{eq:finite} at
fixed prime powers, including the phases $\eta_{j,p}$
and values of $\psi$. By dominated convergence and
\eqref{eq:support} there is a neighborhood away from
the roots on which the limiting joint integrand is a
nonzero constant. In case \eqref{eq:oneslow} put
$L=L_a$ in this paragraph and in case
\eqref{eq:twoslow} put $L=L_a/L_b$. In both cases
at each $p\in E$ the map $v\mapsto L(v)$ is injective
off any pole with continuous inverse near the chosen
image. For the quotient use $a_a b_b-a_b b_a\ne0$.
Write $v_p^L$ for its valuation and $u_p^L$ for its
unit part.

Restrict each $v_p^L$ to its chosen value and $u_p^L$
to a sufficiently small class. This cuts out a set
of positive measure inside that neighborhood. The
restricted integral is nonzero. Expand the valuation
conditions by Fourier inversion on $\Z$ and the unit
conditions on finite unit groups. By Fubini there exist
phases $\alpha_p$ and characters $\xi_p$ of finite
conductor on $\Z_p^\times$ for which the limiting
integral multiplied inside by
\begin{equation}\label{eq:mult}
                      \prod_{p\in E}\alpha_p^{v_p^L}\xi_p(u_p^L)
\end{equation}
is nonzero. This argument uses a single integral even
if $\psi$ does not factor over the primes.

Set $\alpha_p=1$ off $E$ and
\[
                  \Xi(n)=\prod_{p\in E}\xi_p(n/p^{v_p(n)}).
\]
Change $\Theta_a$ to $\Theta_a\Xi$, and in the quotient
case $\Theta_b$ to $\Theta_b\ov{\Xi}$. Use the associated
primitive characters. The extensions on the units in
\eqref{eq:finite} are exactly those just specified even
if a local conductor decreases. We must still fit the
valuation multipliers and the real phase.

\subsection{Fitting the corrections}

Recall the elementary resonance estimate R, (16.1),
from M, (13.3), using the method of \cite{Sound}. For
any unit targets $\gamma_p$ and $N\to\infty$ there
is $u\in[N^{1/4},N^{1/2}]$ such that
\begin{equation}\label{eq:fit}
       \sum_{p\le Z_N}\frac{|p^{\mathrm{i}u}-\gamma_p|^2}{p}=o(1),
                  \qquad Z_N=\frac{\log N}{\lceil(\log\log N)^2\rceil^2}.
\end{equation}
In \eqref{eq:oneslow} use $N=Q$, $\gamma_p=\ov{\Xi(p)\alpha_p}$
and add $u$ to $t_a$. The factor $\eta_{a,p}$ in
\eqref{eq:finite} is thereby multiplied by $\alpha_p+o(1)$
at every fixed prime of $E$. This realizes \eqref{eq:mult}
in the limit. The distance between old and new twists
up to $y_a$ is bounded by \eqref{eq:fit}, the fixed
primes of $E$ and the bounded reciprocal mass from
$Z_Q$ to $y_a$ when $y_a>Z_Q$. The height change is
$O(Q)$ and the real lower bound is automatic since
$Q\to\infty$.

For \eqref{eq:twoslow} first fix a real $\lambda$.
When $Q\to\infty$ take $\lambda=0$. If $Q$ is bounded,
extract limits of all the $M_l$ in \eqref{eq:realtaylor}.
Up to constant phases the original exponential on the
scaled interval converges uniformly to a continuous
function $G(v)$ of modulus one. Adding $\lambda X$
at $a$ and $-\lambda X$ at $b$ multiplies that limit,
up to constant phases, by
\[
                        \exp(\mathrm{i}\lambda(\beta_a-\beta_b)/v).
\]
Some fixed $\lambda$ makes the new integral on $[1,2]$
nonzero by Fourier uniqueness after $v\mapsto1/v$ and
the distinctness of the roots. The whole interval
is allowed at every point.

Use \eqref{eq:fit} with $N=X$ and
$\gamma_p=p^{-\mathrm{i}\lambda X}\ov{\Xi(p)\alpha_p}$.
Add $\lambda X+u$ and its negative at $a,b$.
The further opposite changes $\pm u$ alter the real
phase by only a constant and $o(1)$ uniformly. The
sum of heights is unchanged and the other normalized
moments change by $O(1)$. The distances stay bounded
as before since $y_a,y_b\le(\log X)^C$. The new
valuation multipliers at $a,b$ are the original ones
times $\alpha_p+o(1),\ov{\alpha_p}+o(1)$ at the fixed
primes, as required for \eqref{eq:mult}.

In both cases the profinite mean has modulus bounded
below by dominated convergence on $E$ and
\eqref{eq:profcomp}. The altered sites have
$\log y_j=o(\log X)$ and satisfy \eqref{eq:penalty}
by the original maxima. Hence R, Theorem 1.3(2), gives
\eqref{eq:margin} also for the new parameters. We
have obtained \eqref{eq:three} and completed
Theorem~\ref{thm:choice}.

\subsection{Changing the order}

Here is one consequence which compares two questions
about existence without comparing two norms of the
given weights. Take another fixed order $r\ge2$ and
length $H_r\to\infty$, $H_r\le |J_X|$, and write
$Q_r=\max(1,X/H_r)$. Suppose $Q^s\ll Q_r^r$. If
there is a choice giving a positive upper limit at
$(s,H)$, then there is one at $(r,H_r)$. Indeed the
same pairs pass \eqref{eq:conclusion}, \eqref{eq:margin}
and the support test \eqref{eq:support}. The same
weights from Section~\ref{sec:realization} work by
\eqref{eq:complex} and Section~\ref{sec:witness} with
the new degree. A fixed finite set of such orders and
lengths can therefore use common weights.

In particular for $s,r\ge2$ and $Q^s\asymp Q_r^r$
the two existence questions are equivalent. The same
equivalence with $s=1$ holds under either
\eqref{eq:oneslow} or \eqref{eq:twoslow}, since in
those ranges the two adjustments above require only
the support, distance, moment and maximum bounds.
If $\limsup H/X<1$, one can also obtain the implication
from $(r,H_r)$ to order one at $H$ at arbitrary thresholds
when permitted to multiply $\psi$ by a fixed additive
character of bounded period. Indeed take the character
$e(-\xi n)$ of Section~\ref{sec:witness} and use the
real lower bound in Section~\ref{sec:realization}.
The two examples of Section~\ref{sec:choice} show
why one must specify both the allowed periodic factor
and the length at order one.

%% file: given.tex
\section{Keeping the original weights}\label{sec:given}

We prove the positive assertions of Theorem~\ref{thm:original}.
Suppose $\cN_{s,H}(A)\gg1$ on a subsequence and assume
\eqref{eq:threshold}. Take any primitive characters of
bounded conductor and heights satisfying
\eqref{eq:conclusion}, which exist by
Theorem~\ref{thm:inverse}. In particular
$|\sum_j t_j|\le C Q^s$ for a fixed $C\ge1$ and the
individual heights are bounded by a fixed power of $X$.
In the notation of \eqref{eq:profile} put
\[
  m=\prod_j \frac1X\sum_{n\le X}
     f_j\left(\frac{S_{y_j}(n)}{S_{z_j}(n)}\right)
        h_j(R_{y_j}(n)) B_j(R_{y_j}(n))
        \ov{\chi_j(R_{z_j}(n))}\,R_{z_j}(n)^{-\mathrm{i}t_j}.
\]
The condition in T, Theorem 2.1, with $T=CQ^s$ holds
by \eqref{eq:threshold}. Absorb $h_j$ into $B_j$.
The profile there gives $|m|\gg1$ and
$\|P\|_{U^s(\bZ)}\gg1$ by Jensen's inequality, since
all factors are bounded. Choose a rational $\xi$ as
in Section~\ref{sec:witness}, fixed after extraction,
using $\xi=0$ at $s=1$. Thus
\[
     c_X=m\int_{\bZ}P(v)e(-\xi v)\dd v,\qquad
                  |c_X|\gg1 .
\]

\subsection{How far we can shorten the window}

Let $D(n)=A(n)e^{-\mathrm{i}\Phi(n)}e(-\xi n)$.
Replace $f_j$ and $B_j$ by their products with $n^{-\mathrm{i}t_j}$,
and the periodic factor by $\psi(n)e(-\xi n)$.
This gives exactly $D$. In these new data use
$(\chi_j,0)$. The distance bounds are unchanged, the
scalar is still $m$ and the new profinite factor is
$P(v)e(-\xi v)$. The two pieces of the power of
$R_{z_j}(n)$ in the scalar come from $S_{y_j}(n)/S_{z_j}(n)$
and $R_{y_j}(n)$.

To apply Lemma~\ref{lem:complex} we need a shorter length
at which the profile is still available. For example, at
\eqref{eq:example} the choice $\lfloor\sqrt H\rfloor$
could violate the threshold condition for the first site.
Take instead
\[
   K=\min(\sqrt H,\log y_*),\qquad b_0=\lfloor H/K\rfloor .
\]
Then $b_0\to\infty$, $b_0=o(H)$ and $y_*\succ X/b_0$,
since $X/b_0\ll QK$ and $K\le\log y_*$.
T, Theorem 2.1, applies to $D$ at order one with this
length and $T=1$. The order-one profile gives the required
estimate on the squared moduli of the sliding means by
using the left endpoint as the point $x$. The replacement
in the same theorem applied to $J_X$ gives
\[
          \E_{J_X}D=m\E_{n\in J_X} P(n)e(-\xi n)+o(1)
                        =c_X+o(1).
\]
For the last equality discard valuations above
$\lfloor\log\log X\rfloor$ at primes up to the largest
$z_j$. This affects a set of density $o(1)$ in both
measures by summing the densities of these high prime
powers, counting on a covering prefix at each site.
The remaining function with these exceptions set to
zero has period $X^{o(1)}$, since $\max z_j\le(\log X)^{1/4}$
and the conductors are bounded. Counting on the classes
proves the equality.

Lemma~\ref{lem:complex} now gives \eqref{eq:original}.
For $s\ge2$ the calculation of \eqref{eq:localreal}
uses only this conclusion and the moment bound. It gives
\eqref{eq:every} with the asserted explicit tests.

\subsection{When all windows nearly fill the interval}

For the second assertion of Theorem~\ref{thm:original}
extract a limit for $H/X$. When it is less than one
we have just proved the result under the stated condition.
Suppose $H/X\to1$ and assume only $y_*\to\infty$.
Every allowed window differs from $J_X$ by $o(X)$ points.
The cube counts and the bound on the mass of a vertex
give $\|A\|_{U^s(J_X)}\gg1$. By R, Theorem 1.1, a sum
of $A$ on an interval and residue class of bounded modulus
has modulus $\gg X$. Expand the class indicator into
additive characters. On the variable $n/X$ approximate
the interval indicator to sufficiently small mean absolute
error by a trigonometric polynomial of bounded cost and
period three. Indeed first discretize the two endpoints
on a fixed fine mesh, smooth the fixed indicators, and
approximate uniformly on that circle. Counting on the
mesh controls the same errors on integers.
One linear phase gives a large correlation on $J_X$,
hence on all allowed windows. This proves \eqref{eq:every}
in the remaining case.

%% file: synthesis.tex
\section{Producing a prescribed smooth profile}\label{sec:synthesis}

We now work unconditionally. At two sites, opposite
powers on the cofactors can give a large correlation even
if the two individual scalars tend to zero, as in
R, Section 18, and T, Section 18. We use a sum of powers
at each site. Choosing their common spacing on the order
of $X$ leaves a function of $X/n$ on the diagonal of
the double sum. We first give the two constructions and
then use them to finish Theorem~\ref{thm:original}.

\begin{prop}\label{prop:synthesis}
Use $f_j=h_j=\psi=1$ throughout.
\begin{enumerate}
\item Suppose $y_a\le(\log Q)^C$ at one site, for fixed
$C$. For any fixed smooth $g:\R/\Z\to\C$ there are
$\delta>0$ fixed, $Q^{1/4}\le U\le Q^{1/2}$ and weights
with $B_j=1$ for $j\ne a$, such that
\begin{equation}\label{eq:rotating}
    \cN_{s,H}\left(A(n)-\delta g\left(
                    \frac{U\log L_a(n)}{2\pi}\right)\right)=o(1).
\end{equation}
This holds also with $H$ in the norm replaced by
\emph{any} divergent admissible length, keeping the
same $U$ and weights.
\item Suppose $y_a,y_b\le(\log X)^C$ at two distinct
sites, for fixed $C$. For any fixed smooth
$G:[1,2]\to\C$ there are $\delta>0$ fixed and weights
with $B_j=1$ for $j\notin\{a,b\}$, such that
\begin{equation}\label{eq:smoothprofile}
                   \cN_{s,H}(A(n)-\delta G(n/X))=o(1)
                          \qquad(H=X^{1-o(1)}).
\end{equation}
The weights do not depend on $H$ in this assertion.
\end{enumerate}
In both cases the choices work for every fixed order
$s\ge1$ and every fixed aperture. The factor $\delta$
can depend on the function to be reproduced.
\end{prop}

\subsection{The cost of each Fourier coefficient}

Take the set $I$ of the one or two active sites in the
respective cases. Let $N=Q$ or $N=X$ respectively, so
$y_j\le(\log N)^C$ on $I$. For any fixed real $\lambda$,
choose by \eqref{eq:fit}
\[
  U=\lambda N+u,\quad N^{1/4}\le u\le N^{1/2},\qquad
          \sum_{p\le Z_N}\frac{|p^{\mathrm{i}U}-1|^2}p=o(1)
\]
using the targets $p^{-\mathrm{i}\lambda N}$, where $Z_N$ is as
in \eqref{eq:fit}. For an integer vector $\mathbf l$
indexed by $I$, put
\[
  D_{\mathbf l}(n)=\prod_{j\in I}R_{y_j}(L_j(n))^{\mathrm{i}l_j U},
       \quad \Phi_{\mathbf l}(v)=\sum_{j\in I}l_j U\log L_j(v),
       \quad V_{\mathbf l}(v)=
                   \prod_{j\in I}S_{y_j}(L_j(v))^{-\mathrm{i}l_j U}.
\]
In the last expression we can take $v\in\bZ$ almost
everywhere. Write $c_{\mathbf l}=\int_{\bZ}V_{\mathbf l}$,
which depends on $X$. We claim that for every fixed
$\mathbf l$ and every divergent length $H_0\le|J_X|$,
\begin{equation}\label{eq:erase}
 \cN_{s,H_0}(D_{\mathbf l}-c_{\mathbf l}\exp(\mathrm{i}\Phi_{\mathbf l}))
       =o(1),\qquad
            \inf_{\mathbf l\in\Z^I}
                  \liminf_{X\to\infty}|c_{\mathbf l}|>0 .
\end{equation}

For the first assertion use the centered calculation
\cite[(7.7)]{E} at heights $l_j U$, bounded by a fixed
power of $X$. To specify the model there, use the
multiplicative function $R_{y_j}(n)^{\mathrm{i}l_j U}$ at threshold
$X$, the trivial character and the cutoff
$\exp((\log X)^{1/3})$, which exceeds all the $y_j$ in
question. The profinite factor is exactly $V_{\mathbf l}$.
The prime distances are bounded by our choice of $U$
and Mertens' theorem above $Z_N$. In fact the estimate
(7.7) for the explicit factors uses no inverse result or
prime estimate under GRH. We recall the argument.

Keep the primes up to a large fixed $W$ in $V_{\mathbf l}$.
Replace the rest by their joint Haar mean. On sliding
blocks of a large fixed length $d$ expand the $d_s$-th
power of the norm of the difference, averaging over
starts. Discard cubes with two vertex positions within
a sufficiently large fixed distance, of proportion
$O(1/d)$, so all shifted forms have distinct roots.
In each term separate the integral of the real phase
from the Haar mean in the start variable. In the present
case the phase is common to all the terms and has bounded
variation for fixed $d,\mathbf l$. Indeed each first
difference of its derivative on translating by $O(d)$
is $O_{d,\mathbf l}(|U|/X^2)$, and $s\ge1$, $U=O(X)$.
For the arithmetic factors use T, (4.3)--(4.4), on each
of the finitely many readings, with cutoff $X^\epsilon$
and $\epsilon$ sufficiently small. In more detail,
expanding by divisors gives an error $o(1)$ in every
required fixed moment on integers and on Haar residues.
The coefficient sum of each truncation is at most
$X^{\epsilon+o(1)}$. Each tuple gives one class or none.
On a class the normalized error in replacing the phase
sum by the integral times the density is $O_{d,\mathbf l}(1/X)$
by the variation bound. The total error is $o(1)$.

For $p>W$ the mean of any subproduct of the local
readings at the vertices differs from the product of
the vertex means by $O_s(1/p^2)$ when the roots from
different vertices do not collide modulo $p$. This
follows by expanding around one, since each factor
differs from one on at most $|I|$ classes. In case of
collision the cost is $O_s(1/p)$. A collision requires
$p$ to divide a nonzero integer of size $O(d)$, affine
in the steps with a fixed nonzero coefficient at some
step. For $W$ above all fixed exceptions this happens
on a proportion $O(1/p+1/d)=O(1/p)$ for each relevant
$p$, by counting in that step. Telescoping and averaging
gives cost $O_s(1/W)$. The factorized terms cancel by
centering. Thus the mean of the powers is
$O_s(1/d+1/W)+o(1)$. Use \eqref{eq:paving} and the
maximal inequality as in Section~\ref{sec:reduction}.
The error of this replacement tends to zero as we let
$X$, then $d$, then $W$ tend to infinity.

For every fixed $W$ the part up to $W$ tends to one
in mean absolute value, on integers and on Haar residues.
Indeed $p^{\mathrm{i}U}\to1$ for each fixed $p$ and we may
discard high valuations. The maximal inequality and the
vertex bound apply to this change too. This proves the
first assertion of \eqref{eq:erase}.

For the other assertion, outside the fixed exceptional
primes, the log modulus of the local factor of
$c_{\mathbf l}$ is
\[
         -\frac1p\sum_{j\in I:\,p\le y_j}
                        (1-\Re p^{\mathrm{i}l_jU})+O(p^{-2})
\]
as in Section~\ref{sec:realization}. Up to $Z_N$ the
main terms have sum $o(1)$ for each fixed vector, since
$|1-z^l|\le |l||1-z|$ on the unit circle.
The larger primes in use have bounded reciprocal mass
in terms of $C$, independently of the vector. The
exceptional primes give factors tending to one.
This proves the second assertion, in the indicated
order of infimum and limit inferior. In particular for
some fixed $\eta>0$ and sufficiently slowly increasing
$J_0\to\infty$ we have
\begin{equation}\label{eq:safe}
          |c_{\mathbf l}|\ge\eta
                       \qquad(\max_j |l_j|\le J_0).
\end{equation}

\subsection{One series and the diagonal of two series}

For \eqref{eq:rotating} take $\lambda=0$ and use
\[
          B_a(d)=\delta\sum_{|r|\le J_0}
                       \frac{\widehat g(r)}{c_r}d^{\mathrm{i}rU}.
\]
The Fourier convention is $g(v)=\sum_r\widehat g(r)e(rv)$.
By \eqref{eq:safe} and absolute summability we may take
$\delta>0$ fixed so that the sum of absolute coefficients
is at most one. For any fixed finite range of $r$ use
\eqref{eq:erase}. The tails are bounded in supremum norm
by the corresponding absolute tails times a fixed constant.
This proves \eqref{eq:rotating}.

For two sites take $\lambda=2\pi/(\beta_a-\beta_b)$.
Write $\mathbf l=(r,-r')$ in the order $a,b$.
For fixed $r\ne r'$ the sum of the two heights is
$(r-r')U$ of size comparable to $X$. Since
$Q=X^{o(1)}$, the moment bound divided by $Q^s$
tends to infinity. Thus
\[
              \cN_{s,H}\big(\exp(\mathrm{i}\Phi_{\mathbf l})\big)=o(1)
                                  \qquad(r\ne r').
\]
Here we use the elementary phase estimate
\cite[(7.12) and the following subdivision]{E}, also
unconditional. To see the scales directly, take
$b=\lfloor H X^{-1/(2s)}\rfloor$ in \eqref{eq:paving}.
In the average of the sliding cubes of side $b$ discard
steps of modulus $<\epsilon b$ at cost $O_s(\epsilon+1/b)$.
The alternating sum of the logarithms over each remaining
cube, differentiated twice in the start, has modulus
comparable to $X^{-1}(b/X)^s$, with constants depending
on $\epsilon,r,r'$. Indeed integrate the derivative of
order $s+2$ over the $s$ steps. The leading coefficient
is a nonzero constant times $(r-r')U$, and the fixed
shifts cost a relative $O_{r,r'}(1/X)$. The second
derivative estimate for exponential sums
\cite[Section 4.3]{E} gives cancellation on the starts
since $X^{-1}(b/X)^s=X^{-3/2+o(1)}$. Let $\epsilon$
decrease and use the maximal inequality. Together with
\eqref{eq:erase} this removes every fixed off-diagonal term.

On the diagonal, for fixed $r$,
\begin{equation}\label{eq:diagonal}
           \exp(\mathrm{i}\Phi_{(r,-r)}(n))
                 =(a_a/a_b)^{\mathrm{i}rU}e(rX/n)+o(1)
\end{equation}
uniformly, by expansion to first order since
$U=\lambda X+O(\sqrt X)$. Choose a smooth periodic
$g$ with $g(1/v)=G(v)$ for $1\le v\le2$. The map
$v\mapsto1/v$ identifies this segment with an arc of
length $1/2$. Extend smoothly to a neighborhood, multiply
by a smooth cutoff there and periodize. Here smoothness
on a closed interval can be taken to mean restriction
from a neighborhood.

For $|r|\le J_0$ choose
\[
      b_r b'_r=\delta\frac{\widehat g(r)(a_a/a_b)^{-\mathrm{i}rU}}
                                 {c_{(r,-r)}},\qquad |b_r|=|b'_r|.
\]
We have $\sum_r|\widehat g(r)|^{1/2}<\infty$ by smoothness.
Use \eqref{eq:safe} and choose $\delta>0$ fixed to make
both sums of absolute coefficients at most one. Put
\[
       B_a(d)=\sum_{|r|\le J_0} b_r d^{\mathrm{i}rU},
                   \qquad B_b(d)=\sum_{|r|\le J_0} b'_r d^{-\mathrm{i}rU}.
\]
On every fixed range the diagonal gives the corresponding
Fourier sum of $\delta g(X/n)$ by \eqref{eq:erase}
and \eqref{eq:diagonal}. The absolute tail bound is
uniform in $X$ on both series, so also on the double
sum. This proves \eqref{eq:smoothprofile} and completes
Proposition~\ref{prop:synthesis}.

\subsection{Windows with no signal}

We prove the converses in Theorem~\ref{thm:original}.
Suppose \eqref{eq:threshold} fails. For the second
assertion we suppose it fails on a subsequence with
$H\le(1-\gamma)X$, $\gamma>0$ fixed, and work there.
Extract a limit of $H/X$. All constructions below
are on subsequences and can be extended by zero weights.

If the first condition fails, we may suppose
$y_a\le(\log Q)^C$ on a subsequence with $Q\to\infty$.
In \eqref{eq:rotating} choose $g$ smooth nonnegative,
strictly positive on an arc and identically zero on
another open arc. The angle $U\log L_a(n)/(2\pi)$
is equidistributed modulo one on $J_X$ in the limit.
For any nonzero fixed mode compare the sum to its
integral at cost $O((1+U)/X)$ after normalization,
and integrate to get $O(1/U)$. Here $U\to\infty$
and $U\le\sqrt Q$. On a window of length $H$ its
variation is $O(U/Q)=o(1)$. Thus a positive proportion
of points have a length $H$ window containing them
on which the smooth model is zero, by using a smaller
arc inside the zero set. The global mean of $A$ tends
to $\delta\int g>0$ by \eqref{eq:rotating} at order
one. Hence $\cN_{s,H}(A)\gg1$ also at every other
order by applying the mean bound on $J_X$.

In the remaining case take two thresholds at most
$(\log X)^C$ with $y_*\succ Q$. It follows that
$H=X^{1-o(1)}$, since $\log\log(10+Q)=o(\log\log X)$.
Use \eqref{eq:smoothprofile} with $G$ smooth nonnegative,
positive on some interval, and supported inside
$(1,1+\gamma/4)$ when $H\le(1-\gamma)X$.
When the length ratio tends to one, use any such
function supported inside $(1,5/4)$. Again the global
mean has a positive limit. In the first range there
is a segment of length greater than $H$ by a fixed
multiple of $X$ entirely in the zero set of the model.
Every point in that segment belongs to a length $H$
window in it.

For the second assertion this finishes both examples.
On the indicated windows the norms of $A$ tend to
zero in mean over the corresponding points, by the
error estimates of Proposition~\ref{prop:synthesis}.
They control all the polynomial correlations in
\eqref{eq:every} simultaneously.

Finally suppose \eqref{eq:original} held on a further
subsequence, for any allowed choice of parameters.
If $H/X\to1$ take $I=J_X$ in that estimate and $w$
one third of the indicator of a fixed positive fraction
of the dyadic interval inside the zero set of the model.
The variation of $\exp(-\mathrm{i}\Phi)$ is bounded on $J_X$ by
\eqref{eq:realtaylor}. Subdivide the indicated fraction
into a large fixed number of equal parts up to rounding.
On each part the phase factor can be frozen at arbitrarily
small cost as the number of parts grows. The correlation
of $A$ with $e(-\xi n)$ on each part is $o(1)$ by
\eqref{eq:smoothprofile} at order two with this shorter
length, still $X^{1-o(1)}$. Thus the contribution from
$A$ tends to zero while that of $c_X$ is bounded below
in modulus.

For a length ratio below one, use the length $H$
windows in the zero sets above and $w=1$.
Subtract the Taylor polynomial of degree $s-1$ of
$\Phi$ at the left endpoint. By \eqref{eq:realtaylor}
the remaining phase has bounded first derivative in
the rescaled coordinate. Split the window into $K$
subintervals of equal lengths up to rounding and freeze
this remainder at cost $O(1/K)$. On each subinterval
the polynomial and $e(-\xi n)$ together have degree
less than $\max(2,s)$ as a phase. Use the corresponding
estimate of Proposition~\ref{prop:synthesis} at this
order, minimum length $\lfloor H/K\rfloor$ and aperture
$2K$ for each fixed $K$. This makes the correlations
on all the pieces small in mean over the chosen points.
Let $K$ tend to infinity. The resulting vanishing of
the mean absolute demodulated averages contradicts
\eqref{eq:original} on a set of positive relative size.
This finishes the proof of Theorem~\ref{thm:original}.

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in
formulating the problems, developing the proofs and examples,
writing the manuscript, checking the sources and carrying
out the internal reviews. These are proposed proofs. No part
is claimed to have been verified and understood by a human.
The new results here have not been formally verified in Lean.